\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{booktabs}
\usepackage{needspace}
\definecolor{ink}{HTML}{184D63}
\definecolor{minusc}{HTML}{B4472E}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={The Gaussian free field limit of square ice in planar domains},pdfauthor={Yan Ru Pei},pdfkeywords={square ice, six-vertex model, height function, graph homomorphism, Gaussian free field, scaling limit}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\1}{\mathbf 1}
\newcommand{\ev}{\mathsf E}
\newcommand{\od}{\mathsf O}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\cG}{\mathcal G}
\newcommand{\cK}{\mathcal K}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\osc}{osc}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{inputA}{Input}

\newcommand{\paperdoi}{10.5281/zenodo.25620995}
\title{\bfseries The Gaussian free field limit of\\ square ice in planar domains}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 24, 2026\\[3pt]\small\href{https://doi.org/\paperdoi}{\texttt{https://doi.org/\paperdoi}}}
\begin{document}
\maketitle
\begin{abstract}
Take a uniformly random integer-valued function on a lattice domain in \(\Z^2\) that changes by exactly one along every edge and is constant on the boundary. This is the height function of square ice, the six-vertex model with all weights equal. We prove that it converges to a multiple of the Gaussian free field with zero boundary values when the lattice domains are bounded by simple circuits and approximate a bounded simply connected domain. The multiple is \(\sqrt{6/\pi}\). This answers a question of Duminil-Copin, Harel, Laslier, Raoufi and Ray for bounded domains with such approximations. For the diamond \(\abs{v_1}+\abs{v_2}\le L\) it proves the first half of a conjecture recorded by Peled and Spinka. All correlations converge, and so do the joint laws and moments of the integrals against bounded, almost everywhere continuous test functions with compact support in the domain. The compact support is not needed if the area of the approximating domains outside the domain tends to zero. The proof starts from recent preprints on the same model in the whole plane, by Duminil-Copin, Kozlowski, Lammers and Manolescu, by Averous, Duminil-Copin, He, Lammers and Manolescu, by OpenAI, and by the author. They are not refereed. We state exactly which results we use and how they were checked with AI tools. A version of the theorem also follows by combining three recent preprints. The proof of the step from the plane to domains given here is different and specific to square ice. It compares the two laws through clusters of walls between spins, whose number is controlled by circuits.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The model and the result}

A \emph{height function} on a set \(V\subset\Z^2\) is a function \(h:V\to\Z\) with \(\abs{h(u)-h(v)}=1\) for all nearest neighbours \(u,v\in V\). Its gradient is a configuration of arrows that satisfies the ice rule, and the uniform law on height functions is \emph{square ice} \cite{Lieb}, the six-vertex model with weights \(a=b=c=1\). It also describes proper colorings of \(\Z^2\) with three colors, through \(h\) modulo \(3\).

A point \(v\in\Z^2\) is \emph{even} or \emph{odd} according to the parity of \(v_1+v_2\). Join two even points by an edge if they are opposite corners of a unit square, and call this graph \(\ev\). A \emph{circuit} is a simple cycle in \(\ev\). An \emph{even domain} \(G\) consists of all points of \(\Z^2\) on or inside a circuit, which we call \(\partial G\). We study the uniform law on height functions on \(G\) with \(h=0\) on \(\partial G\). For any other constant value subtract the constant. For circuits of odd points shift the lattice by one step.

Let \(D\subset\R^2\) be a bounded simply connected domain. For \(\delta>0\) let \(G_\delta\) be an even domain and let \(D_\delta\subset\R^2\) be the closed region bounded by the rescaled circuit \(\delta\,\partial G_\delta\). We say that \(G_\delta\) \emph{approximates} \(D\) if, as \(\delta\to0\),
\begin{enumerate}
\item[(D1)] all \(D_\delta\) lie in one bounded set,
\item[(D2)] every compact subset of \(D\) lies in the interior of \(D_\delta\) for small \(\delta\),
\item[(D3)] every point of \(\partial D\) is a limit of points of \(\partial D_\delta\).
\end{enumerate}
Conditions (D2) and (D3) are the convergence of domains in the sense of Carath\'eodory \cite[Section~1.4 and Theorem~1.8]{Pom}. The boundary of \(D\) may be rough. Let \(g_D\) be the Green function of \(-\Delta\) on \(D\) with zero boundary values, so \(g_D(x,y)=-\frac1{2\pi}\log\abs{x-y}+O(1)\) as \(y\to x\). For \(x\in D\) let \(h_\delta(x)\) be the height at a point of \(\Z^2\) nearest to \(x/\delta\), and for a function \(\varphi\) let
\[
 \langle h_\delta,\varphi\rangle=\delta^2\sum_{v\in G_\delta}h(v)\,\varphi(\delta v).
\]

\begin{theorem}\label{th:main}
Let \(G_\delta\) approximate the bounded simply connected domain \(D\), and let \(h\) be uniform among the height functions on \(G_\delta\) with \(h=0\) on \(\partial G_\delta\). Put \(\sigma^2=6/\pi\).
\begin{enumerate}
\item[(a)] For every \(k\ge1\), locally uniformly on the set of \(k\)-tuples of distinct points of \(D\),
\[
 \E\Bigl[\prod_{i=1}^kh_\delta(x_i)\Bigr]\longrightarrow\sigma^k\sum_\pi\prod_{\{i,j\}\in\pi}g_D(x_i,x_j),
\]
where \(\pi\) runs over the pairings of \(\{1,\dots,k\}\). The right side is zero for odd \(k\).
\item[(b)] Let \(\varphi_1,\dots,\varphi_m\) be bounded, continuous almost everywhere, and zero outside a compact subset of \(D\). Then \((\langle h_\delta,\varphi_i\rangle)_i\) converges in law and in all joint moments to a centred Gaussian vector with covariances \(\sigma^2\iint g_D(x,y)\,\varphi_i(x)\varphi_j(y)\,\dd x\,\dd y\).
\item[(c)] If the area of \(D_\delta\setminus D\) tends to zero, then (b) holds for all bounded functions \(\varphi_i\) on \(\R^2\) that are continuous almost everywhere.
\end{enumerate}
\end{theorem}

So \(h_\delta\) converges to \(\sqrt{6/\pi}\,\Gamma_D\), where \(\Gamma_D\) is the Gaussian free field on \(D\) with zero boundary values. Duminil-Copin, Harel, Laslier, Raoufi and Ray asked for this convergence in \cite[Question~1.6]{DHLRR}, for simply connected domains in general. There the boundary circuits may touch themselves. Theorem~\ref{th:main} answers the question for bounded domains that are approximated, in the sense of (D1) to (D3), by domains whose boundary circuits are simple. Remark~\ref{re:touch} adds some circuits that touch themselves.

\begin{remark}\label{re:touch}
In \cite{DHLRR} the boundary circuit may touch itself without crossing itself. Suppose that it touches itself only from outside, that is, it is a union of simple circuits that have disjoint interiors and no common edges. Then the domain is a union of even domains that meet at boundary points, where \(h=0\). So the heights on the parts are independent. If the original domains satisfy (D1) to (D3), so does the part \(G'_\delta\) that contains a fixed point of \(D\). Indeed a compact connected subset of \(D\) lies in the interior for small \(\delta\), hence in one part. For (D3) let \(b\in\partial D\), and take a point of \(D\) and a point of \(\partial D_\delta\), both close to \(b\). The segment between them starts in the interior of the part and leaves it, so it meets the boundary of the part. Theorem~\ref{th:main} (a) and (b) follow for such domains. We do not treat boundary circuits that touch themselves from inside or that run along an edge in both directions.
\end{remark}

For the diamond, let \(h_L\) be uniform among the height functions on \(\{v\in\Z^2:\abs{v_1}+\abs{v_2}\le L\}\) that vanish on \(\abs{v_1}+\abs{v_2}=L\).

\begin{corollary}\label{co:diamond}
As \(L\to\infty\), the rescaled heights \(x\mapsto h_L(\lfloor Lx\rfloor)\) converge to \(\sqrt{6/\pi}\) times the Gaussian free field on the diamond \(D=\{\abs{x_1}+\abs{x_2}<1\}\) with zero boundary values, in the sense of Theorem~\ref{th:main}, with all bounded and almost everywhere continuous test functions allowed. In particular the limiting covariance at two points is \(\frac6\pi g_D(x,y)=\frac3{\pi^2}\log\frac1{\abs{x-y}}+O(1)\).
\end{corollary}
\begin{proof}
Let first \(L\) be even. The points with \(\abs{v_1}+\abs{v_2}=L\) are even and form a circuit through \((L,0),(L-1,1),\dots,(0,L),\dots\). The points on or inside it are those of the diamond. With \(\delta=1/L\) the region \(D_\delta\) is exactly the closure of \(D\), so (D1) to (D3) hold and \(D_\delta\setminus D\) has area zero. For odd \(L\) the boundary points are odd, and we shift the lattice by one step. The approximation then holds with \(D_\delta\) translated by \(1/L\), and the area of \(D_\delta\setminus D\) tends to zero.
\end{proof}

Peled and Spinka \cite[Section~2.3, after Theorem~2.2]{PS} record the conjecture that \(h_L\), with \(L\) even, converges to the Gaussian free field, and that its level lines converge to the conformal loop ensemble with parameter \(4\). They do not specify a constant or a mode of convergence. Corollary~\ref{co:diamond} proves the first half. We do not treat the level lines.

\subsection{What was known}

Chandgotia, Peled, Sheffield and Tassy \cite{CPST} proved that square ice is delocalized, that is, the variance of \(h_L(0)\) tends to infinity. Duminil-Copin, Harel, Laslier, Raoufi and Ray \cite{DHLRR} proved that it is of order \(\log L\) and developed crossing estimates for the heights. Duminil-Copin, Karrila, Manolescu and Oulamara \cite{DKMO} extended this to the six-vertex weights \(a=b=1\), \(1\le c\le2\). Wu \cite{Wu} proved a mixing property and a central limit theorem for the height at one point and at several points, divided by constants of the order of the square root of the logarithm. The paper says that the Gaussian free field limit of square ice remains open.

In the whole plane the limit was known at \(c=\sqrt2\), where the model reduces to free fermions, and for weights close to it. See the references in \cite{DKLM,ADHLM}. For larger ranges there are now two theorems. Duminil-Copin, Kozlowski, Lammers and Manolescu \cite{DKLM} proved convergence to the Gaussian free field for \(\sqrt3\le c\le2\). An OpenAI manuscript \cite{OAI225} gives a proof for every \(0<c\le2\), with the variance \(\sigma^2=1/\arcsin(c/2)\). At \(c=1\) this is \(6/\pi\).

For domains, Averous, Duminil-Copin, He, Lammers and Manolescu \cite[Theorem~1.4]{ADHLM} proved convergence for piecewise constant data with jumps \(\pm1\), at every \(\Delta=1-c^2/2\) for which the plane limit is the Gaussian free field. They name \(-1<\Delta\le-\frac12\) and a neighbourhood of \(\Delta=0\) as the values known at that time. Square ice has \(\Delta=\frac12\). A second OpenAI manuscript \cite[Theorem~2.3]{OAI233} treats zero data in Jordan domains for \(1<c\le2\), together with the Ashkin--Teller currents. Its coupling constants would be infinite at \(c=1\), so it does not cover this case. In \cite[Corollary~1.7]{PeiU} it is noted that the plane theorem of \cite{OAI225} at a value \(c\in[1,2]\) implies the theorems of \cite{ADHLM} for domains at this value. So a version of Theorem~\ref{th:main} follows from the three preprints \cite{OAI225,ADHLM,PeiU}.

So the convergence itself already follows from these preprints, in the setting of \cite{ADHLM}. What is new is the proof. It uses only statements about the plane, and none of the theorems of \cite{ADHLM,OAI233} for domains. It is short, because for square ice with constant boundary values the open edges of the percolation in \cite{DKLM,ADHLM} are a function of the spins, and the heights in a domain are heights of the plane under a simple condition.

\subsection{What is used and how it was checked}\label{ssec:status}

We use five statements about square ice in the plane. They are listed as Inputs A to E in Section~\ref{ssec:inputs}, with their sources and ranges. They come from \cite{DKLM}, \cite{OAI225} and \cite{ADHLM}, which are preprints that have not been refereed, and from the author's preprints \cite{PeiU,PeiT,PeiN}, which have not been refereed either. We checked the proofs of these statements with AI assistance. As far as we know no human referee has checked them, and none has checked this paper. Where a printed proof needs an additional argument at \(c=1\), we give it in Appendix~\ref{app:one} or~\ref{app:value}, or cite a public text that contains it. The checks are not equally deep. The value of the constant \(\sigma^2\) (Input~\ref{in:value}) depends on \cite[Theorem~4.3]{DKLM} at \(c=1\). This proof was checked least, and only one AI reader went through it in full. The other parts of Theorem~\ref{th:main} do not depend on this value. If one leaves out Input~\ref{in:value}, the theorem holds with some constant \(\sigma^2\in(0,\infty)\), and Lemma~\ref{le:two} contains the proof that it is not zero. We state the theorem without a condition on this basis.

\subsection{Idea of the proof}

Encode \(h\) modulo \(4\) by a spin at every even point and a spin at every odd point. Given the even spins, the odd spins are constant on clusters of odd points and are otherwise independent fair coins. This gives \(h(x)=\sum_K\tau_Ka_K(x)\), where \(K\) runs over the clusters that surround \(x\), \(\tau_K=\pm1\) are fair coins and \(\abs{a_K}\le2\). So correlations are controlled by the number of clusters around several points. This number is almost the same as the number of nested circuits of alternating sign, and circuits can be explored from the outside to the inside with uniform estimates (Section~\ref{sec:clusters}).

The law in a domain is the plane law conditioned on the heights modulo \(4\) near the boundary of the domain. By the approximate independence of \cite{ADHLM} events inside a small disc that are unlikely in the plane remain unlikely in the domain. So the approximate harmonicity of the height in the plane carries over to the domain, and every limit of the correlations is harmonic in each variable (Section~\ref{sec:harmonic}). Its size near the boundary and near the diagonal follows from the cluster estimates. This determines the limit up to a constant, and the constant is computed by a coupling with the plane at small scales. The higher correlations follow by induction (Section~\ref{sec:ident}).

\section{Spins, circuits and inputs}\label{sec:setup}

\subsection{Conventions}\label{ssec:conv}

From here to the end of Section~\ref{sec:clusters} we use lattice units. We write \(\abs{\cdot}\) for the sup norm on \(\R^2\) when we speak of boxes, and \(\Lambda_r(x)=\{v\in\Z^2:\abs{v-x}\le r\}\) for \(x\in\R^2\). \emph{Paths} without further specification are nearest neighbour paths in \(\Z^2\). Let \(\od\) be the graph on the odd points in which opposite corners of a unit square are joined. The two diagonals of a unit square are an edge of \(\ev\) and an edge of \(\od\). We call these two edges \emph{dual} to each other. The graphs \(\ev\) and \(\od\) are square lattices, and each is the planar dual of the other. An edge between nearest neighbours meets edges of \(\ev\) only at even points.

For a circuit \(C\) let \([C]\) be the set of points of \(\Z^2\) on or inside \(C\). We say that \(C\) \emph{surrounds} a set \(A\) if \(A\subset[C]\). Two consecutive vertices of \(C\) have two common odd neighbours, one inside \(C\) and one outside. A straight path from a point not on \(C\) can only cross \(C\) at a vertex of \(C\). It follows that
\begin{equation}\label{eq:conn}
\parbox{0.86\textwidth}{\emph{\([C]\) is connected for nearest neighbour paths, and every point that is not strictly inside \(C\) can be joined to infinity by a path without points strictly inside \(C\).}}
\end{equation}
Let \(A\) be a finite set of odd points that is connected in \(\od\), and let \(A_\infty\) be the infinite connected component of \(\od\setminus A\). The edges of \(\od\) between \(A\) and \(A_\infty\) form a minimal cut, since \(A_\infty\) and its complement are connected in \(\od\). So their dual edges form a circuit. We denote it by \(\gamma(A)\) and call it the \emph{contour} of \(A\). It surrounds \(A\). If \(A\) lies inside a circuit \(C\), then \([\gamma(A)]\subset[C]\), because the odd points outside \(C\) are connected in \(\od\) and belong to \(A_\infty\).

\begin{lemma}\label{le:outer}
Let two circuits surround the points \(x\ne y\). Then one of the two surrounds the other, or their union contains a circuit that surrounds both. In particular a finite set of circuits that is closed under taking such circuits in unions has an outermost element, if it is not empty.
\end{lemma}
\begin{proof}
Let \(B,B'\) be the closed discs bounded by the circuits \(C,C'\). Suppose that neither of them contains the other. If \(C\) and \(C'\) have two common vertices, then \(C\cup C'\) is a \(2\)-connected plane graph, and its outer face is bounded by a cycle, which surrounds both circuits. We show that there are two common vertices. Suppose that \(C\) has points strictly inside \(C'\). It also has points outside \(C'\), since \(B\not\subset B'\). If \(C\) and \(C'\) had at most one common vertex, \(C\) without this vertex would be connected and would not meet \(C'\), a contradiction. The same holds with \(C\) and \(C'\) exchanged. If neither circuit has a point strictly inside the other one, the interiors of \(B\) and \(B'\) are disjoint. Then \(x,y\in B\cap B'\) are common vertices.
\end{proof}

\subsection{Spins and clusters}\label{ssec:spins}

Let \(h\) be a height function that is even at even points. Put
\begin{equation}\label{eq:spins}
 \eta(v)=(-1)^{h(v)/2}\ (v\text{ even}),\qquad \tau(w)=(-1)^{(h(w)-1)/2}\ (w\text{ odd}).
\end{equation}
Then \(h(w)-h(v)=\eta(v)\tau(w)\) for neighbours \(v\) and \(w\). On a unit square with even corners \(u,u'\) and odd corners \(w,w'\) the sum of the increments is \((\eta(u)-\eta(u'))(\tau(w)-\tau(w'))\). So
\begin{equation}\label{eq:square}
 \eta(u)=\eta(u')\quad\text{or}\quad\tau(w)=\tau(w')\qquad\text{on every unit square.}
\end{equation}
Let \(G\) be an even domain. A nearest neighbour cycle in \(G\) encloses whole unit squares of \(G\). So the height functions on \(G\) with \(h=0\) on \(\partial G\) are in bijection with the pairs \((\eta,\tau)\) on \(G\) with \(\eta=+\) on \(\partial G\) that satisfy \eqref{eq:square} on the unit squares inside \(\partial G\).

An edge \(ww'\) of \(\od\) is a \emph{wall} if its dual edge \(uu'\) has \(\eta(u)\ne\eta(u')\). A \emph{cluster} is a connected component of the graph on the odd points whose edges are the walls. A single odd point can be a cluster. By \eqref{eq:square} \(\tau\) has to be constant on clusters and is otherwise arbitrary. So for the uniform law on heights
\begin{equation}\label{eq:weight}
\parbox{0.86\textwidth}{\emph{\(\eta\) has a probability proportional to \(2^{n(\eta)}\), where \(n(\eta)\) is the number of clusters in \(G\). Given \(\eta\), \(\tau\) takes independent fair values \(\tau_K=\pm1\) on the clusters \(K\).}}
\end{equation}
We write \(\mu_G^+\) for this law, and \(\mu_G^-\) for the law with \(\eta=-\) on \(\partial G\). This is the percolation representation of \cite{DKLM,ADHLM} at \(c=1\). There an edge of \(\ev\) with equal spins at its ends is open with probability \(1/c=1\), so the open edges are determined by \(\eta\).

An edge of a circuit with constant spin is not dual to a wall, so no cluster has points on both sides of the circuit. If \(\eta=s\) on a circuit \(C\) in \(G\), then \(n(\eta)\) is the sum of the numbers of clusters inside and outside \(C\). This gives the \emph{Markov property}. Conditionally on \(\eta=s\) on \(C\) and on all spins outside \(C\), the spins inside have the law \(\mu_C^s\), where we write \(\mu_C^s\) for \(\mu^s_{[C]}\).

\begin{lemma}[Positive association]\label{le:fkg}
Let \(G\) be an even domain, and prescribe the values of \(\eta\) on a set of even points of \(G\) that contains \(\partial G\), with a constant value on \(\partial G\). The conditional law of \(\eta\) under the weights \eqref{eq:weight} is positively associated, and it increases stochastically with the prescribed values. In particular \(\mu_G^-\le\mu_G^+\), and for \(G\subset G'\) the law \(\mu_G^+\) dominates the law of \(\eta\) on \(G\) under \(\mu_{G'}^+\).
\end{lemma}
\begin{proof}
Consider all configurations that are constant on \(\partial G\). This set is closed under the pointwise minimum \(\wedge\) and maximum \(\vee\). Let \(\omega^+\) and \(\omega^-\) be the unions of the edges of \(\ev\) in \(G\) with two ends of spin \(+\), respectively \(-\). Let \(f(\omega)\) be the number of connected components of \(\R^2\setminus\omega\). The clusters correspond to the bounded components of the complement of \(\omega^+\cup\omega^-\). Since \(\omega^+\) and \(\omega^-\) are disjoint compact graphs, Euler's formula gives \(n(\eta)=f(\omega^+\cup\omega^-)-1=f(\omega^+)+f(\omega^-)-2\).

Consider the finite graph whose vertices are the odd points of \(G\) and one more vertex, which represents the outside, and whose edges are dual to the edges of \(\ev\) in \(G\). For a set \(S\) of its edges let \(k(S)\) be the number of components of the graph with edge set \(S\). Let \(S(\eta)\) be the set of edges whose dual edge does not have two ends of spin \(+\). Then \(f(\omega^+)=k(S(\eta))\). For two spin configurations \(\eta,\eta'\) we have \(S(\eta\wedge\eta')=S(\eta)\cup S(\eta')\) and \(S(\eta\vee\eta')\subset S(\eta)\cap S(\eta')\). The rank of a set of edges is submodular, so \(k\) is supermodular, and \(k\) is decreasing. Hence
\[
 k(S(\eta\wedge\eta'))+k(S(\eta\vee\eta'))\ge k(S(\eta)\cup S(\eta'))+k(S(\eta)\cap S(\eta'))\ge k(S(\eta))+k(S(\eta')).
\]
The same holds for \(f(\omega^-)\) by exchanging the signs. So \(2^{n(\eta)}\) satisfies the lattice condition of Fortuin, Kasteleyn and Ginibre \cite{FKG}. All weights are positive. So the condition passes to every law obtained by prescribing some spins. This gives positive association by \cite{FKG} and monotonicity in the prescribed values by \cite{Holley}. The last two statements follow, because by the Markov property \(\mu_G^+\) is the law of \(\eta\) on \(G\) under \(\mu_{G'}^+\) given \(\eta=+\) on \(\partial G\).
\end{proof}

\subsection{Circuits}\label{ssec:circuits}

A circuit with \(\eta=s\) on all its vertices is an \(s\)-circuit. The next statement is \cite[Theorem~16.4 and Corollary~16.6]{DKLM} at \(c=1\), up to the form of the constant. It rests on \cite[Theorem~1.4]{DKMO}, which is refereed. We give the proof in Appendix~\ref{app:one}.

\begin{proposition}[Circuits]\label{pr:rsw}
There is \(p\in(0,1)\) with the following property. Let \(r\ge4\) and \(x\in\R^2\), let \(G\) be an even domain such that \(\Lambda_{2r}(x)\) lies strictly inside \(\partial G\), and let \(s,s'\in\{+,-\}\). Under \(\mu_G^{s'}\), conditionally on any values of \(\eta\) outside \(\Lambda_{2r}(x)\), the probability that there is an \(s\)-circuit in \(\Lambda_{2r}(x)\setminus\Lambda_r(x)\) that surrounds \(\Lambda_r(x)\) is at least \(p\).
\end{proposition}

For the rest of the paper we extend the spins in \(G\) to the whole lattice. Under \(\mu_G^s\) we put \(\eta=s\) at all even points outside \(G\), and we let \(\tau\) take independent fair values at the odd points outside \(G\), which are clusters of one point each. For \(s=+\) this extends \(h\) to a height function on \(\Z^2\) with \(h=0\) at the even points outside \(G\).

\begin{corollary}\label{co:rsw}
There are \(C<\infty\) and \(\alpha>0\) such that for every even domain \(G\) and every sign \(s\), under \(\mu_G^s\), the following holds.
\begin{enumerate}
\item[(a)] For \(x_1,\dots,x_l\in\R^2\) and \(r_1,\dots,r_l\ge4\), with probability at least \(p^l\) there is for every \(i\) an \(s\)-circuit in \(\Lambda_{2r_i}(x_i)\setminus\Lambda_{r_i}(x_i)\) around \(\Lambda_{r_i}(x_i)\). If all boxes \(\Lambda_{2r_i}(x_i)\) lie strictly inside \(\partial G\), the same holds for \((-s)\)-circuits.
\item[(b)] Let \(x\in\R^2\) and \(4\le r\le R\). With probability at least \(1-C(r/R)^\alpha\) there is an \(s\)-circuit in \(\Lambda_R(x)\setminus\Lambda_r(x)\) around \(\Lambda_r(x)\).
\end{enumerate}
\end{corollary}
\begin{proof}
Let \(s=+\). Let \(G'\) be an even domain that contains \(G\) and all boxes strictly inside, and let \(A=\{\eta=+\text{ on }\partial G\}\). The existence of \(+\)circuits in given annuli is increasing, and \(A\) is increasing. By Lemma~\ref{le:fkg} and Proposition~\ref{pr:rsw} the probability under \(\mu_{G'}^+(\,\cdot\mid A)\) of all circuits in (a) is at least the product of the single probabilities under \(\mu_{G'}^+\), hence at least \(p^l\). For (b) consider the annuli \(\Lambda_{2^{i+1}r}(x)\setminus\Lambda_{2^ir}(x)\) in \(\Lambda_R(x)\) from the outside to the inside. Given \(A\) and all spins outside \(\Lambda_{2^{i+1}r}(x)\), the \(i\)-th annulus contains a \(+\)circuit around \(\Lambda_{2^ir}(x)\) with probability at least \(p\), again by Lemma~\ref{le:fkg} and Proposition~\ref{pr:rsw}. So all annuli fail with probability at most \((1-p)^{\lfloor\log_2(R/r)\rfloor}\). By the Markov property the law of \(\eta\) on \(G\) is \(\mu_G^+\), and setting all spins outside \(G\) to \(+\) only helps. The last statement in (a) follows from positive association of \(\mu_G^+\) and Proposition~\ref{pr:rsw}.
\end{proof}

We often use circuits around several overlapping boxes.

\begin{lemma}[Chains]\label{le:chain}
Let \(t\ge4\), let \(c_1,\dots,c_l\in\R^2\) satisfy \(\abs{c_i-c_{i+1}}\le t\), and let \(C_i\) be an \(s\)-circuit in \(\Lambda_{2t}(c_i)\) that surrounds \(\Lambda_t(c_i)\). Then \(C_1\cup\dots\cup C_l\) contains an \(s\)-circuit that surrounds all \(\Lambda_t(c_i)\).
\end{lemma}
\begin{proof}
Let \(A\) be the set of odd points inside some \(C_i\). The odd points inside one \(C_i\) are connected in \(\od\), and \(\Lambda_t(c_i)\cap\Lambda_t(c_{i+1})\) contains odd points. So \(A\) is connected in \(\od\). An edge of the contour \(\gamma(A)\) is dual to an edge \(ww'\) with \(w\) inside some \(C_i\) and \(w'\) outside. So it is an edge of this \(C_i\).
\end{proof}

\begin{lemma}[Coupling]\label{le:coupling}
Let \(G\subset G'\) be even domains with \(\Lambda_R(x)\) strictly inside \(\partial G\), and let \(4\le r\le R\). There is a coupling of the spins \(\eta\) under \(\mu_G^+\) and \(\eta'\) under \(\mu_{G'}^+\) such that, with probability at least \(1-C(r/R)^\alpha\), both have spin \(+\) on one circuit \(\cC\) in \(\Lambda_R(x)\setminus\Lambda_r(x)\) around \(\Lambda_r(x)\), and \(\eta=\eta'\) inside \(\cC\).
\end{lemma}
\begin{proof}
Reveal the pairs \((\eta(v),\eta'(v))\) one after the other, in an order that may depend on what has been revealed. By Lemma~\ref{le:fkg} we can keep \(\eta\ge\eta'\) at each step, because both conditional laws are conditional laws of \(\mu_{G'}^+\) with ordered prescribed values, where \(\eta=+\) is prescribed on \(\partial G\) and outside \(G\). Reveal first all points outside \(\Lambda_R(x)\). Then, as long as there is a point \(v\) that is not yet revealed and has a common odd neighbour with a point that lies outside \(\Lambda_R(x)\) or has been revealed with \(\eta'=-\), reveal such a point \(v\). Stop when there is no such point, or when a point of \(\Lambda_r(x)\) is revealed.

Let \(W\) be the set of odd points that have a neighbour outside \(\Lambda_R(x)\) or a revealed neighbour with \(\eta'=-\), together with all odd points outside \(\Lambda_R(x)\). The set \(W\) is connected in \(\od\), because the four neighbours of an even point form a cycle in \(\od\), and a revealed point in \(\Lambda_R(x)\) has a neighbour that was already in \(W\).

Suppose that the procedure stops without a point of \(\Lambda_r(x)\). Then all neighbours of the points of \(W\) in \(\Lambda_R(x)\) are revealed, and the odd points of \(\Lambda_r(x)\) are not in \(W\). Since \(r\ge4\), they lie in one component \(H\) of \(\od\setminus W\). The complement of \(H\) is connected in \(\od\), because \(W\) is connected and every other component of \(\od\setminus W\) is joined to \(W\) by an edge. So the edges between \(H\) and its complement are dual to a circuit \(\cC\) that surrounds \(H\). Let \(uu'\) be an edge of \(\cC\), dual to \(ww'\) with \(w\in W\) and \(w'\in H\). As \(u,u'\) are neighbours of \(w'\notin W\), they lie in \(\Lambda_R(x)\) and do not have \(\eta'=-\) among the revealed values. As they are neighbours of \(w\in W\), they are revealed. So \(\eta'=+\) on \(\cC\), and therefore \(\eta=+\) on \(\cC\). A revealed point in \(\Lambda_R(x)\) is a neighbour of a point of \(W\), so it is not strictly inside \(\cC\), and no point of \(\Lambda_r(x)\) lies on \(\cC\). By the Markov property both conditional laws inside \(\cC\) are \(\mu_{\cC}^+\), and we take the same sample.

If \(\eta'\) has a \(+\)circuit in \(\Lambda_R(x)\setminus\Lambda_r(x)\) around \(\Lambda_r(x)\), then no point strictly inside it is revealed, so the procedure does not reach \(\Lambda_r(x)\). By Corollary~\ref{co:rsw}(b) this has probability at least \(1-C(r/R)^\alpha\).
\end{proof}

\subsection{The plane}\label{ssec:plane}

Let \(X\) be an increasing function of finitely many spins \(\eta\). By Lemma~\ref{le:fkg}, \(\mu_G^+(X)\) decreases to a limit as \(G\uparrow\Z^2\). By Lemma~\ref{le:coupling}, and by the Markov property for \(\mu_G^-\) with the outermost \(+\)circuit in a large annulus, \(\mu_G^-(X)\) has the same limit. In the limit law almost surely every bounded set is surrounded by a \(+\)circuit, so all clusters are finite. We let \(\tau\) take independent fair values on them and call the resulting law of \((\eta,\tau)\) the \emph{plane law} \(\mu\). It determines \(h\) up to a constant in \(4\Z\), and \(h\) modulo \(4\) takes the value \(0\) or \(2\) at even points. Differences of heights in a box are determined by the spins inside any circuit of constant sign around the box. So by Lemma~\ref{le:coupling} the laws of these differences under \(\mu_G^+\) converge to the law under \(\mu\) as \(G\uparrow\Z^2\). Given \(h\) modulo \(4\) on a finite set, all heights compatible with it have the same probability in finite domains. So under \(\mu\) we have the following property.
\begin{equation}\label{eq:gibbs}
\parbox{0.86\textwidth}{\emph{Let \(V\) be a finite set of points. Given \(h\) on \(\Z^2\setminus V\), the heights on \(V\) are uniform among the values that give a height function.}}
\end{equation}
The same holds in an even domain \(G\) for sets \(V\) that do not meet \(\partial G\).

\subsection{The inputs}\label{ssec:inputs}

\begin{inputA}[The plane law]\label{in:plane}
The law of the differences of \(h\) under \(\mu\) is the limit of the uniform laws on balanced arrow configurations on the tori \(\Z/M\Z\times\Z/L\Z\), as first \(M\to\infty\) and then \(L\to\infty\) through even numbers. It is invariant under all automorphisms of \(\Z^2\).
\end{inputA}

This is \cite[Theorem~2.2, Theorem~17.1 and Lemma~18.7]{DKLM}, stated for \(1\le c\le2\). See also \cite[Proposition~7.3]{PeiU} and \cite[Lemma~A.3]{PeiT}. So the plane laws in \cite{DKLM}, \cite{ADHLM} and \cite{OAI225} at \(c=1\) are all equal to \(\mu\).

For \(x\in\R^2\) let \(h(x)\) be the height at a point of \(\Z^2\) nearest to \(x\), with a fixed rule for ties. For \(x,x',y,y'\in\R^2\) with \(\{x,x'\}\cap\{y,y'\}=\emptyset\) let
\begin{equation}\label{eq:K}
 \cK(x,x';y,y')=\frac1{2\pi}\log\frac{\abs{x-y'}_2\,\abs{x'-y}_2}{\abs{x-y}_2\,\abs{x'-y'}_2},
\end{equation}
with the Euclidean norm. This is the covariance of the increments \(\Gamma(x)-\Gamma(x')\) and \(\Gamma(y)-\Gamma(y')\) of the Gaussian free field \(\Gamma\) in the plane.

\begin{inputA}[Covariance of increments]\label{in:cov}
There is \(\sigma^2\in[0,\infty)\) such that, as \(\delta\to0\),
\[
 \E_\mu\bigl[(h(x/\delta)-h(x'/\delta))(h(y/\delta)-h(y'/\delta))\bigr]\longrightarrow\sigma^2\,\cK(x,x';y,y'),
\]
uniformly on compact sets of \((x,x',y,y')\) with \(\{x,x'\}\cap\{y,y'\}=\emptyset\).
\end{inputA}

This is \cite[Proposition~7.5]{OAI225} for two increments, at \(c=1\). The manuscript proves it for every fixed \(0<c\le2\), as a part of its Theorem~1.1(3). Everything we say in this paper about \cite{OAI225} refers to the version of September 23, 2026 at commit \texttt{4eaee87} of the repository. We do not assume that \(\sigma^2>0\).

For the third input we need a definition from \cite{ADHLM}. A \emph{closed tube} of quality \(\vartheta\in(0,1)\) at scale \(r\) is a union of at most \(\vartheta^{-2}\) boxes \(\Lambda_{\vartheta r}(x_i)\) with distinct centres \(x_i\in2\vartheta r\Z^2\) in cyclic order, consecutive centres at Euclidean distance \(2\vartheta r\), such that the segments between consecutive centres form a simple closed polygon. It \emph{separates} two sets if it meets neither of them, and one of them lies inside the polygon and the other one outside. If \(R\subset\Z^2\) is connected, \(h\) modulo \(4\) on \(R\) determines the differences of \(h\) on \(R\). We write \(\osc_R(h)\) for the largest one.

\begin{inputA}[Approximate independence]\label{in:indep}
For all \(\vartheta\in(0,1)\) and \(b<\infty\) there are \(r_0,C<\infty\) such that for \(r\ge r_0\) the following holds. Let \(R_1,R_2\subset\Lambda_{r/\vartheta}(0)\) be connected sets of diameter at least \(\vartheta r\) that are separated by a closed tube of quality \(\vartheta\) at scale \(r\). For \(i=1,2\) let \(F_i=\{h\equiv\xi_i\text{ modulo }4\text{ on }R_i\}\), where \(\mu(F_i)>0\) and \(\osc_{R_i}(\xi_i)\le b\). Then \(\mu(F_1\cap F_2)\le C\,\mu(F_1)\,\mu(F_2)\).
\end{inputA}

This is the upper bound in \cite[Lemma~4.4]{ADHLM}, stated for \(1\le c\le2\). A proof with more details is in \cite[Proposition~B.1]{PeiT}.

For \(x\in\Z^2\) and \(R\ge1\) let
\[
 \Delta_Rh(x)=h(x)-\frac1{2\pi}\int_0^{2\pi}h\bigl(x+R(\cos\phi,\sin\phi)\bigr)\,\dd\phi ,
\]
and let \(\cG_{x,R}\) be the \(\sigma\)-algebra generated by the differences of \(h\) outside \(\Lambda_{4R}(x)\).

\begin{inputA}[Approximate harmonicity]\label{in:harm}
For every \(q<\infty\), \(\ \E_\mu\bigl|\E_\mu[\Delta_Rh(x)\mid\cG_{x,R}]\bigr|^q\to0\) as \(R\to\infty\).
\end{inputA}

By Input~\ref{in:plane} the left side does not depend on \(x\). This is the approximate harmonicity of \cite[Theorem~2.5 and (29)]{ADHLM}, which is stated there as convergence in probability, for every \(\Delta\) at which the plane limit is known. The form in \(L^q\) is proved in \cite[Appendix~C]{PeiT}. The plane limit enters there only through covariances of two increments, that is, through Input~\ref{in:cov}. The range \(\sqrt3\le c<2\) that is fixed in \cite{PeiT} plays no role for this proof except at the points listed in Appendix~\ref{app:one}.

\begin{inputA}[The constant]\label{in:value}
In Input~\ref{in:cov}, \(\sigma^2=6/\pi\).
\end{inputA}

This is the value \(1/\arcsin(c/2)\) at \(c=1\). It is stated in \cite[Theorem~1.1]{OAI225}, where it is taken from \cite[Theorems~4.3 and~4.4]{DKLM}. These two theorems are stated for \(1\le c\le2\). See Appendix~\ref{app:value}.

\section{Clusters around points}\label{sec:clusters}

In this section \(G\) is an even domain with the law \(\mu_G^+\), extended to \(\Z^2\) as in Section~\ref{ssec:circuits}. All constants are independent of \(G\).

\subsection{The height as a sum over clusters}

\begin{lemma}\label{le:clusters}
Given \(\eta\), there are integers \(a_K(x)\) for the clusters \(K\) and \(x\in\Z^2\) such that \(h(x)=\sum_K\tau_Ka_K(x)\), with a finite sum for every \(x\). They have the following properties.
\begin{enumerate}
\item[(i)] \(a_K\) is constant on every connected component of \(\Z^2\setminus K\), and it is zero on the infinite one.
\item[(ii)] There is \(\beta_K\in\{1,-1\}\) with \(a_K=\beta_K\) on \(K\) and \(a_K\in\{0,2\beta_K\}\) on \(\Z^2\setminus K\).
\item[(iii)] \(\eta(v)=(-1)^{\#\{K:\,a_K(v)\ne0\}}\) for even \(v\).
\item[(iv)] If \(a_K(x)\ne0\), then \(x\) lies strictly inside the contour \(\gamma(K)\).
\end{enumerate}
\end{lemma}
\begin{proof}
Let \(x_0\) be an even point outside \(G\). Along a path from \(x_0\) to \(x\) the height is the sum of the increments \(\eta(v)\tau(w)\) for the steps from an even point \(v\) to an odd point \(w\), and \(-\eta(v)\tau(w)\) for the steps from \(w\) to \(v\). As \(\tau\) is constant on clusters, this is a linear form \(\sum_K\tau_Ka_K(x)\) with integer coefficients. The height exists for every choice of the signs \(\tau_K\), so the linear form does not depend on the path. It does not depend on \(x_0\) either, because \(h=0\) at all even points outside \(G\) for all choices of the signs.

A step that does not use a point of \(K\) does not change \(a_K\). This gives the first part of (i). The infinite component contains even points outside \(G\), where \(a_K=0\). For (ii) let \(w\in K\) and let \(v\) be a neighbour of \(w\). Then \(a_K(w)=a_K(v)+\eta(v)\). Two points of \(K\) that are joined by a wall have a common neighbour. So \(a_K\) is constant on \(K\), say \(a_K=\beta_K\), and \(a_K(v)=\beta_K-\eta(v)\) for all neighbours \(v\) of \(K\). Let \(w\) be a point of \(K\) with the largest second coordinate. The point above it is even and lies in the infinite component of \(\Z^2\setminus K\), so \(a_K=0\) there and \(\beta_K=\pm1\). Hence \(a_K(v)\in\{0,2\beta_K\}\) for all neighbours \(v\) of \(K\). Every component of \(\Z^2\setminus K\) contains such a neighbour. For even \(v\), (ii) gives \(h(v)/2\equiv\#\{K:a_K(v)\ne0\}\) modulo \(2\), which is (iii). By \eqref{eq:conn} a point that is not strictly inside \(\gamma(K)\) can be joined to infinity by a path without points strictly inside \(\gamma(K)\), hence without points of \(K\). So it lies in the infinite component, and (iv) follows from (i).
\end{proof}

Let \(M_{xy}\) be the number of clusters \(K\) with \(a_K(x)a_K(y)\ne0\). Given \(\eta\), the mean of a product \(\tau_{K_1}\cdots\tau_{K_k}\) is zero unless every cluster occurs an even number of times. So
\begin{equation}\label{eq:wick}
 \Bigl|\E\Bigl[\prod_{i=1}^kh(x_i)\,\Big|\,\eta\Bigr]\Bigr|\le2^k\sum_\pi\prod_{\{i,j\}\in\pi}M_{x_ix_j},
\end{equation}
where \(\pi\) runs over the pairings. For \(k=2\)
\begin{equation}\label{eq:two}
 \E[h(x)h(y)\mid\eta]=\sum_Ka_K(x)a_K(y),
\end{equation}
and by Lemma~\ref{le:clusters}(ii) the terms on the right side are not negative, and at least \(1\) if they are not zero.

\subsection{Clusters and circuits}

Let \(x\ne y\) be points of \(G\). Put \(\gamma_0=\partial G\). Let \(\gamma_{j+1}\) be the outermost circuit of sign \((-1)^{j+1}\) that lies strictly inside \(\gamma_j\) and surrounds \(x\) and \(y\), if there is one (Lemma~\ref{le:outer}). Let \(N\) be the index of the last circuit in this sequence.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.44]
 \begin{scope}
 \foreach \i in {-4,...,4}{\foreach \j in {-4,...,4}{
   \pgfmathtruncatemacro{\s}{abs(\i)+abs(\j)}
   \pgfmathtruncatemacro{\q}{mod(\s,2)}
   \ifnum\s<5 \ifnum\q=0 \fill[ink] (\i,\j) circle (0.13);\else \draw[black!70] (\i,\j) circle (0.12);\fi\fi}}
 \draw[ink,thick] (4,0)--(0,4)--(-4,0)--(0,-4)--cycle;
 \node at (0,-5.2) {\small \(L=4\)};
 \end{scope}
 \begin{scope}[xshift=13.2cm]
 \draw[ink,very thick] (0,0) ellipse (6.6 and 4.4);
 \draw[black!28,line width=4pt] (0.1,0) ellipse (5.5 and 3.65);
 \draw[minusc,very thick] (0.2,0) ellipse (4.5 and 2.95);
 \draw[black!28,line width=4pt] (0.2,0) ellipse (3.6 and 2.25);
 \draw[ink,very thick] (0.1,0) ellipse (2.75 and 1.55);
 \fill (-1.1,0.1) circle (0.12) node[right] {\small \(x\)};
 \fill (1.1,-0.2) circle (0.12) node[right] {\small \(y\)};
 \node[ink] at (6.25,2.9) {\small \(\gamma_0\)};
 \node[black!75,fill=white,inner sep=1pt] at (0.1,3.65) {\small \(K_1\)};
 \node[minusc] at (0.1,-2.95) [fill=white,inner sep=1pt] {\small \(\gamma_1\)};
 \node[black!75,fill=white,inner sep=1pt] at (0.2,2.25) {\small \(K_2\)};
 \node[ink] at (0.1,-1.55) [fill=white,inner sep=1pt] {\small \(\gamma_2\)};
 \end{scope}
\end{tikzpicture}
\caption{Left: the diamond with \(L=4\). Filled points are even, and the line is the boundary circuit. Right: circuits of alternating sign around \(x\) and \(y\), and the clusters between them (Lemma~\ref{le:interlace}).}
\label{fig:clusters}
\end{figure}

\begin{lemma}[Interlacing]\label{le:interlace}
We have \(N\le M_{xy}\le N+1\). The clusters counted by \(M_{xy}\) can be ordered as \(K_1,K_2,\dots\) from the outside to the inside, such that for \(i\le N\) the cluster \(K_i\) lies between \(\gamma_{i-1}\) and \(\gamma_i\).
\end{lemma}
\begin{proof}
We say that a cluster \(K\) \emph{encloses} a point \(z\) if \(z\in K\) or \(z\) lies in a finite component of \(\Z^2\setminus K\). A cluster \(K'\ne K\) lies in one component of \(\Z^2\setminus K\), because two points joined by a wall have a common neighbour, which is even.

\emph{Step 1: order.} Let \(K\ne K'\) both enclose \(z\). We claim that one of them, say \(K'\), lies in a finite component \(H\) of \(\Z^2\setminus K\), that \(K\) lies in the infinite component of \(\Z^2\setminus K'\), and that \(z\in H\). Consider a point of \(K\cup K'\) with the largest second coordinate. It can be joined to infinity by a path that meets \(K\cup K'\) only at its start. So one of the two clusters, say \(K\), lies in the infinite component of \(\Z^2\setminus K'\). Suppose that \(z\in K\), or that \(z\) lies in a component \(H\) of \(\Z^2\setminus K\) that does not contain \(K'\). In the second case walk from \(z\) in \(H\) to a neighbour of \(K\) and then to \(K\). In both cases one can continue from \(K\) to infinity without a point of \(K'\). So \(K'\) does not enclose \(z\), a contradiction. Hence \(z\) and \(K'\) lie in the same component of \(\Z^2\setminus K\), and it is finite because \(K\) encloses \(z\).

By Lemma~\ref{le:clusters}(i) the clusters counted by \(M_{xy}\) enclose \(x\) and \(y\). By the claim they are totally ordered. Let \(K_1,\dots,K_M\) be this order, from the outside to the inside. For \(i<j\) the cluster \(K_j\) and the points \(x,y\) lie in one finite component of \(\Z^2\setminus K_i\).

\emph{Step 2: signs of the contours.} The edges of \(\gamma(K_i)\) are dual to edges of \(\od\) that are not walls, so \(\eta\) is constant on \(\gamma(K_i)\). Let \(u\) be a vertex of \(\gamma(K_i)\), and let \(w\in K_i\) be a neighbour of \(u\). By Lemma~\ref{le:clusters}(iv) \(a_{K_i}(u)=0\). Let \(K\ne K_i\) with \(a_K(u)\ne0\). Then \(u\notin K\), and \(u\), \(w\) and so \(K_i\) lie in one finite component \(H\) of \(\Z^2\setminus K\). By Step 1 for \(z=x\), if \(K\) encloses \(x\), then \(x\in H\). If \(K\) does not enclose \(x\), then \(x\) can be joined to infinity without a point of \(K\), and this path does not meet \(H\supset K_i\). This contradicts that \(K_i\) encloses \(x\). So \(x\in H\), and in the same way \(y\in H\). Therefore \(a_K(x)=a_K(y)=a_K(u)\ne0\), and \(K\) is one of \(K_1,\dots,K_{i-1}\). Conversely, for \(j<i\) the points \(u\), \(w\), \(x\) lie in the same component of \(\Z^2\setminus K_j\), so \(a_{K_j}(u)=a_{K_j}(x)\ne0\). By Lemma~\ref{le:clusters}(iii) the sign of \(\gamma(K_i)\) is \((-1)^{i-1}\).

\emph{Step 3: \(M\le N+1\).} \(K_{i+1}\) lies in a finite component of \(\Z^2\setminus K_i\). By \eqref{eq:conn} it lies inside \(\gamma(K_i)\), and so \([\gamma(K_{i+1})]\subset[\gamma(K_i)]\). These contours have different signs, so they are disjoint. They surround \(x\) and \(y\) by Lemma~\ref{le:clusters}(iv). We show by induction that for \(1\le i\le M-1\) the circuit \(\gamma_i\) exists and surrounds \(\gamma(K_{i+1})\). The circuit \(\gamma(K_{i+1})\) has the sign \((-1)^i\) and lies strictly inside \(\gamma(K_i)\), which is surrounded by \(\gamma_{i-1}\). So it is one of the circuits among which \(\gamma_i\) is the outermost one. This proves \(N\ge M-1\). Moreover \(K_i\) lies inside \(\gamma_{i-1}\) for all \(i\le M\).

\emph{Step 4: \(M\ge N\).} Let \(1\le j\le N\), \(v\in\gamma_{j-1}\) and \(v'\in\gamma_j\). Every cluster lies inside or outside of each of these circuits. If \(K\) lies outside \(\gamma_{j-1}\), then \(a_K\) is constant on \([\gamma_{j-1}]\) by \eqref{eq:conn} and Lemma~\ref{le:clusters}(i), so \(a_K(v)=a_K(v')\). If \(K\) lies inside \(\gamma_{j-1}\), then \(a_K(v)=0\) by Lemma~\ref{le:clusters}(iv), because \([\gamma(K)]\subset[\gamma_{j-1}]\). As \(\eta(v)\ne\eta(v')\), Lemma~\ref{le:clusters}(iii) gives a cluster \(K\) with \(a_K(v')\ne0=a_K(v)\). It lies inside \(\gamma_{j-1}\). It lies outside \(\gamma_j\), since otherwise \(a_K(v')=0\). So \(a_K\) is constant on \([\gamma_j]\), and \(a_K(x)=a_K(y)=a_K(v')\ne0\). Hence \(K\) is one of the \(K_i\).

So for every \(j\le N\) there is at least one \(K_i\) between \(\gamma_{j-1}\) and \(\gamma_j\). This gives \(M\ge N\). If \(K_i\) lies inside a circuit \(\gamma_j\), so does \(K_{i+1}\), and by Step 3 \(K_i\) lies inside \(\gamma_{i-1}\). Therefore \(K_1\) is the only cluster of the list between \(\gamma_0\) and \(\gamma_1\), then \(K_2\) is the only one between \(\gamma_1\) and \(\gamma_2\), and so on up to \(K_N\).
\end{proof}

\subsection{Moments}

For \(S>0\) let \(M^S_{xy}\) be the number of clusters \(K\) with \(a_K(x)a_K(y)\ne0\) that contain a point of \(\Lambda_S(x)\).

\begin{lemma}\label{le:moments}
For every \(q<\infty\) there is \(C_q\) such that for all even domains \(G\), all \(S>0\) and all \(x,y\in\Z^2\)
\[
 \norm{M^S_{xy}}_q\le C_q\Bigl(1+\log^+\frac S{\max(\abs{x-y},1)}\Bigr).
\]
\end{lemma}
\begin{proof}
If \(x\notin G\), at most the cluster \(\{x\}\) is counted. The same holds for \(y\). So let \(x,y\in G\). If \(x=y\), let \(x'\) be a neighbour of \(x\) in \(G\). Only the cluster that contains the odd one of the two points can have \(a_K(x)\ne0=a_K(x')\). So \(M^S_{xx}\le M^S_{xx'}+1\), and we may assume \(x\ne y\).

Let \(\rho_j\) be the smallest \(\abs{v-x}\) for vertices \(v\) of \(\gamma_j\). Let \(i\le N\) and suppose that \(K_i\) has a point in \(\Lambda_S(x)\). By Lemma~\ref{le:interlace} this point is outside \(\gamma_i\). A path in \(\Lambda_S(x)\) from this point to \(x\) visits \(\gamma_i\), so \(\rho_i\le S\). Hence
\begin{equation}\label{eq:count}
 M^S_{xy}\le1+\#\{1\le j\le N:\rho_j\le S\}.
\end{equation}
The \(\rho_j\) are decreasing, and at most \(\abs{\Lambda_{64}(x)}\) of them are below \(64\), because the circuits \(\gamma_j\) are disjoint.

\emph{One step.} Let \(j\ge0\), \(\rho=\rho_j\ge64\) and \(t=\rho/16\). The circuit \(\gamma_j\) is determined by the spins on and outside it. Given these, the spins inside have the law \(\mu_{\gamma_j}^s\), where \(s=(-1)^j\). We now put \(\eta=s\) at all points outside \(\gamma_j\). This does not change the circuits strictly inside \(\gamma_j\). Let \(b\) be a vertex of \(\gamma_j\) with \(\abs{b-x}=\rho\), and choose \(17\) equally spaced points \(c_1=b,\dots,c_{17}=x\) on the segment from \(b\) to \(x\). By Corollary~\ref{co:rsw}(a) and Lemma~\ref{le:chain}, with probability at least \(p_0=p^{17}\) there is an \(s\)-circuit \(C\) that surrounds \(b\) and \(x\) and lies in the convex set \(U=[b,x]+[-2t,2t]^2\). Assume that it exists.

Let \(e\) be a coordinate direction in which \(b\) has distance \(\rho\) from \(x\), and walk from \(x\) in the direction opposite to \(b\) along \(e\). Points on this ray at distance more than \(2t\) from \(x\) are not in \(U\). The ray meets \(\gamma_j\) at a distance at least \(\rho>2t\), so \(\gamma_j\) has a vertex that is not surrounded by \(C\). It also has the vertex \(b\in[C]\). So \(\gamma_j\) and \(C\) have a common vertex, and \(\gamma_j\cup C\) is connected. The ray meets \(C\) at a distance at most \(2t\).

Let \(\gamma'\) be a circuit of sign \(-s\) strictly inside \(\gamma_j\) that surrounds \(x\). It does not meet the connected set \(\gamma_j\cup C\), and \(\gamma_j\) is outside \(\gamma'\). So \(C\) is outside \(\gamma'\). As \(x\in[\gamma']\cap[C]\) and \(\gamma'\) does not meet \(C\), we get \([\gamma']\subset[C]\). This has two consequences. First, the ray meets \(\gamma'\) before it meets \(C\), so \(\gamma'\) has a vertex at distance at most \(2t=\rho/8\) from \(x\). Second, \([\gamma']\subset U\), and the points of \(U\) have distance at most \(\rho+2t=\frac98\rho\) from \(x\). So \(\gamma'\) cannot surround \(y\) if \(\rho\le\abs{x-y}/2\).

\emph{Conclusion.} Given the spins on and outside \(\gamma_j\), with probability at least \(p_0\) either \(\gamma_{j+1}\) does not exist or \(\rho_{j+1}\le\rho_j/8\), as long as \(\rho_j\ge64\). If also \(\rho_j\le\abs{x-y}/2\), then with probability at least \(p_0\) the sequence stops. Call this event a success. Among the indices \(j\) with \(64\le\rho_j\le S\) there can be at most \(\log_2^+(S/\abs{x-y})+3\) successes. So the number of these indices is at most a sum of as many independent geometric variables with parameter \(p_0\). With \eqref{eq:count} this proves the lemma.
\end{proof}

\subsection{Blocking}\label{ssec:blocking}

From now on we rescale. Let \(G_\delta\) approximate \(D\). We write \(\PP_\delta\) and \(\E_\delta\) for the law \(\mu^+_{G_\delta}\), and in macroscopic coordinates we write \(h(x)\) for the height at the point of \(\Z^2\) nearest to \(x/\delta\), \(\Lambda_r(x)\) for the points \(v\in\delta\Z^2\) with \(\abs{v-x}\le r\), and \(M_{xy}\) for the count at the nearest lattice points. For \(k\ge1\) let
\[
 \Phi_k(x_1,\dots,x_k)=\E_\delta[h(x_1)\cdots h(x_k)].
\]
By the symmetry \(h\mapsto-h\), \(\Phi_k=0\) for odd \(k\). By (D1) all clusters inside \(\partial G_\delta\) meet \(\Lambda_S(x)\) for a fixed \(S\) and all \(x\in D_\delta\). So \eqref{eq:wick}, H\"older's inequality and Lemma~\ref{le:moments} give
\begin{equation}\label{eq:apriori}
 \abs{\Phi_k(x_1,\dots,x_k)}\le C_k\sum_\pi\prod_{\{i,j\}\in\pi}\Bigl(1+\log^+\frac1{\max(\abs{x_i-x_j},\delta)}\Bigr)
\end{equation}
for all \(x_i\in D_\delta\), with \(C_k\) independent of \(\delta\).

\begin{lemma}\label{le:block}
There are \(C<\infty\) and \(\alpha>0\), independent of \(\delta\), such that for \(\varrho\in(0,1]\) the following holds.
\begin{enumerate}
\item[(a)] Let \(x,y\in D_\delta\), \(\dist(x,\partial D_\delta)\le d\) and \(\abs{x-y}\ge\varrho\). Then \(\PP_\delta[M_{xy}\ge1]\le C\bigl((d+\delta)/\varrho\bigr)^\alpha\).
\item[(b)] Let \(k\) be even, let \(x,x',x_2,\dots,x_k\in D_\delta\) satisfy \(\abs{x-x'}\le\eps\), \(\abs{x-x_j}\ge\varrho\) and \(\abs{x_i-x_j}\ge\varrho\) for \(i\ne j\). Then
\[
 \abs{\Phi_k(x,x_2,\dots,x_k)-\Phi_k(x',x_2,\dots,x_k)}\le C_{k,\varrho}\,(\eps+\delta)^{\alpha/2}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We may assume that \((d+\delta)/\varrho\) is small. By Corollary~\ref{co:rsw}(b), with probability at least \(1-C((d+\delta)/\varrho)^\alpha\) there is a \(+\)circuit \(C\) in \(\Lambda_{\varrho/2}(x)\) around \(\Lambda_{2d+4\delta}(x)\). The circuit \(\partial G_\delta\) has a vertex surrounded by \(C\). It surrounds \(y\), which is not surrounded by \(C\). So the two circuits have a common vertex \(b\). Let \(K\) be a cluster inside \(\partial G_\delta\). If \(K\) is inside \(C\), then \(a_K(y)=0\) by Lemma~\ref{le:clusters}(iv). If \(K\) is outside \(C\), then \(a_K\) is constant on \([C]\), so \(a_K(x)=a_K(b)\). As \(b\in\partial G_\delta\) is not strictly inside \(\gamma(K)\), this is zero. So \(M_{xy}=0\).

(b) Let \(\eps+\delta\) be small compared with \(\varrho\). Let \(\cC\) be the event that there is a \(+\)circuit \(C\) in \(\Lambda_{\varrho/2}(x)\) around \(\Lambda_{2\eps+4\delta}(x)\). On \(\cC\) a cluster outside \(C\) has \(a_K(x)=a_K(x')\), and a cluster inside \(C\) has \(a_K(x_j)=0\) for \(j\ge2\). Expand \(\E[(h(x)-h(x'))\prod_{j\ge2}h(x_j)\mid\eta]\) into a sum over clusters. A nonzero term needs a cluster \(K\) with \(a_K(x)\ne a_K(x')\) that occurs once more in the product. There is none, so the conditional mean is zero on \(\cC\). On the complement, which has probability at most \(C_\varrho(\eps+\delta)^\alpha\), use \eqref{eq:wick}, Lemma~\ref{le:moments} and the Cauchy--Schwarz inequality. All pairs of points that occur are at distance at least \(\varrho/2\).
\end{proof}

By \eqref{eq:apriori}, Lemma~\ref{le:block}(b) and the theorem of Arzel\`a and Ascoli, every sequence \(\delta\to0\) has a subsequence along which all \(\Phi_k\) converge, locally uniformly on the set of \(k\)-tuples of distinct points of \(D\), to continuous functions \(\Psi_k\). We fix such a subsequence until the end of Section~\ref{sec:ident}. For \(k\ge2\) and fixed distinct \(x_2,\dots,x_k\in D\)
\begin{equation}\label{eq:zero}
 \Psi_k(x_1,\dots,x_k)\to0\qquad\text{as }\dist(x_1,\partial D)\to0 .
\end{equation}
Indeed let \(d=\dist(x_1,\partial D)\). By (D3) \(\dist(x_1,\partial D_\delta)\le2d\) for small \(\delta\). In each term of \eqref{eq:wick} the point \(x_1\) is paired with some \(x_j\), and the term vanishes if \(M_{x_1x_j}=0\). So Lemma~\ref{le:block}(a), Lemma~\ref{le:moments} and the Cauchy--Schwarz inequality bound the left side by \(C\,d^{\alpha/2}\), with \(C\) depending on \(x_2,\dots,x_k\).

\section{Harmonicity}\label{sec:harmonic}

We transfer Input~\ref{in:harm} from the plane to \(G_\delta\). This needs a bound on the oscillation of the height along a connected set around a given point. The bound is a version of \cite[Proposition~3.3]{PeiT}, and the proof follows the one given there.

\subsection{A height gap estimate}

\begin{lemma}\label{le:cross}
There are \(C<\infty\) and \(\varrho<1\) with the following property. Let \(m\ge1\) be an integer, \(z\in\Z^2\), and let \(G\) be an even domain that contains \(\Lambda_{8m}(z)\) strictly inside \(\partial G\). In coordinates relative to \(z\) let \(R=\{v:5m+1\le v_1\le6m-1,\ \abs{v_2}\le6m\}\). Under \(\mu_G^\pm\), the probability that there are \(j\) disjoint paths of \(\ev\) in \(R\) from the left side to the right side, with constant spin on each of them and spins that alternate from top to bottom, is at most \(C\varrho^j\).
\end{lemma}
\begin{proof}
A \emph{crossing} is a path of \(\ev\) in \(R\) from the column \(v_1=5m+1\) to the column \(v_1=6m-1\) that visits these two columns only at its ends. Every path as in the lemma contains one. The number of disjoint paths is at most \(12m+1\), so we may assume that \(m\) is large.

Fix a sign \(s\). Let \(\alpha_1\) be the highest crossing of spin \(s\), let \(\alpha_2\) be the highest crossing of spin \(-s\) below \(\alpha_1\), and so on. If there are \(j\) alternating crossings as in the lemma and the first one has spin \(s\), then by induction \(\alpha_i\) exists and lies weakly above the \(i\)-th of them, for all \(i\le j\). The event that \(\alpha_i\) is a given crossing \(\alpha\) is determined by the spins in \(R\) on and above \(\alpha\). So it suffices to show the following. Let \(\alpha\) be a crossing and let \(\mathcal F\) be a set of prescribed spins on and above \(\alpha\) in \(R\), with spin \(s\) on \(\alpha\). Then
\begin{equation}\label{eq:block}
 \mu_G^\pm(\text{there is a crossing of spin }-s\text{ below }\alpha\mid\mathcal F)\le1-p_1
\end{equation}
with a constant \(p_1>0\). This gives the lemma with \(\varrho=1-p_1\) and \(C=2/\varrho\). By symmetry let \(s=+\).

Let \(X\) be the event that there is a path of \(\ev\) of spin \(+\) that starts on \(\alpha\), stays below \(\alpha\) and between the columns \(5m+1\) and \(6m-1\) after that, and reaches a point with \(v_2<-6m\). On \(X\) there is no crossing of spin \(-\) below \(\alpha\). Let \(Q\) be the largest even domain in \(\{v:5m-1\le v_1\le6m+1,\ \abs{v_2}\le6m+\lceil m/2\rceil\}\). Its left and right sides consist of zigzag lines that contain all even points of the columns \(5m\) and \(6m\) with \(\abs{v_2}\le6m+1\). The event \(X\) is increasing and \(\{\eta=-\text{ on }\partial Q\}\) is decreasing. By Lemma~\ref{le:fkg} and the Markov property
\begin{equation}\label{eq:cross1}
 \mu_G^\pm(X\mid\mathcal F)\ge\mu_G^\pm(X\mid\mathcal F,\ \eta=-\text{ on }\partial Q)=\mu_Q^-(X\mid\mathcal F).
\end{equation}
Join the two ends of \(\alpha\) by one edge each to \(\partial Q\). Together with the lower arc of \(\partial Q\) we get a circuit. Let \(P\) be the even domain bounded by it. Its boundary consists of the arc \(\alpha\) of spin \(+\), an arc of spin \(-\) and the two joining edges \(f_1,f_2\).

We claim that under \(\mu_Q^-(\,\cdot\mid\eta=+\text{ on }\alpha)\) the spins inside \(P\) and outside \(P\) are independent. The walls that cross \(\partial P\) are the edges dual to \(f_1\) and \(f_2\). Consider the connected component, in the subgraph of \(\ev\) on the points of \(P\) with spin \(+\), that contains \(\alpha\). The boundary of this component towards the arc of spin \(-\) is dual to a path of walls in \(P\) that joins the dual edges of \(f_1\) and \(f_2\). So the odd ends of these two edges inside \(P\) belong to the same cluster of the walls in \(P\), for every configuration inside. Therefore the number of clusters in \(Q\) is the number of clusters formed by the walls inside \(P\), plus a number that depends only on the spins outside \(P\). This proves the claim.

The event \(X\) depends on the spins in \(P\), and the points of \(\mathcal F\) that are not on \(\alpha\) lie outside \(P\). Let \(X'\) be the event that there is a path of \(\ev\) of spin \(+\) between the columns \(5m+1\) and \(6m-1\) from a point with \(v_2>6m\) to a point with \(v_2<-6m\), inside \(Q\). Such a path meets \(\alpha\), and its part after the last visit to \(\alpha\) shows that \(X\) occurs. So by the claim and Lemma~\ref{le:fkg}
\[
 \mu_Q^-(X\mid\mathcal F)=\mu_Q^-(X\mid\eta=+\text{ on }\alpha)\ge\mu_Q^-(X'\mid\eta=+\text{ on }\alpha)\ge\mu_Q^-(X').
\]
To bound the last probability let \(t=\lfloor m/16\rfloor\), and choose at most \(300\) points on the line \(v_1=5m+\lfloor m/2\rfloor\) from \(v_2=6m+1\) to \(v_2=-6m-1\) with consecutive distances at most \(t\). The boxes of radius \(2t\) around them lie strictly inside \(\partial Q\) and between the two columns, for large \(m\). By Corollary~\ref{co:rsw}(a) and Lemma~\ref{le:chain}, with probability at least \(p_1=p^{300}\) there is a \(+\)circuit in the union of these boxes that surrounds all the points. It has a vertex with \(v_2>6m\) and one with \(v_2<-6m\), so \(X'\) occurs.
\end{proof}

\begin{lemma}[Height gap]\label{le:gap}
There are \(C<\infty\) and \(a>0\) with the following property. Let \(m\), \(z\) and \(G\) be as in Lemma~\ref{le:cross}. Under \(\mu_G^+\) the probability that there are two paths \(A_1,A_2\) in \(\{v:5m\le\abs{v-z}\le6m\}\), each from \(\{\abs{v-z}=5m\}\) to \(\{\abs{v-z}=6m\}\), with \(\min_{A_1}h-\max_{A_2}h\ge t\) is at most \(C\ee^{-at}\) for all \(t\ge0\).
\end{lemma}
\begin{proof}
For bounded \(m\) differences of heights in \(\Lambda_{6m}(z)\) are bounded, so let \(m\) be large. Take \(A_1\) and \(A_2\) simple. They are disjoint if \(t>0\), and they divide the annulus into two sectors. Let \(\Sigma\) be one of them. Let \(\kappa_1<\dots<\kappa_J\) be the even integers strictly between \(\max_{A_2}h\) and \(\min_{A_1}h\), so \(J\ge t/2-1\). Let \(ww'\) be an edge of \(\od\) with \(h(w)<\kappa<h(w')\) for an even integer \(\kappa\). As \(w\) and \(w'\) have common neighbours, \(h(w)=\kappa-1\), \(h(w')=\kappa+1\), and both ends of the dual edge have height \(\kappa\). So a path of \(\od\) in \(\Sigma\) from \(A_2\) to \(A_1\) crosses an edge of \(\ev\) whose two ends have height \(\kappa_1\). By planar duality in \(\Sigma\) there is a path \(\Gamma_1\) of \(\ev\) in \(\Sigma\) with constant height \(\kappa_1\) that starts at distance at most \(5m+1\) from \(z\) and ends at distance at least \(6m-1\). The odd points of \(\Sigma\) next to \(\Gamma_1\) have height at most \(\kappa_1+1<\kappa_2\). So the same argument in the part of \(\Sigma\) between \(\Gamma_1\) and \(A_1\) gives a path \(\Gamma_2\) of height \(\kappa_2\), and so on. The paths \(\Gamma_1,\dots,\Gamma_J\) are disjoint and lie in this order in \(\Sigma\), and their spins alternate because \(\kappa_{i+1}=\kappa_i+2\).

The end points of the \(\Gamma_i\) are in cyclic order near the boundary of \(\Lambda_{6m}(z)\). So at least \(\lfloor J/8\rfloor\) consecutive ones are on the same side of this box, say on the right side. The part of such a path after its last visit to the column \(v_1=5m+1\), and up to its first visit to the column \(v_1=6m-1\), is a path in the rectangle \(R\) of Lemma~\ref{le:cross}. These paths are disjoint and alternate from top to bottom, and the lemma applies with \(j=\lfloor J/8\rfloor\). The other three sides are treated in the same way.
\end{proof}

\subsection{Comparison with the plane}

Fix \(z\in D\) and \(r>0\) such that the closed square with centre \(z\) and side \(16r\) lies in \(D\). We use lattice units again. Let \(z_\delta\in\Z^2\) be a point nearest to \(z/\delta\) and \(m=\lfloor r/\delta\rfloor\). For small \(\delta\) the box \(\Lambda_{8m}(z_\delta)\) lies strictly inside \(\partial G_\delta\).

\begin{lemma}\label{le:contig}
For every \(\vartheta>0\) there is \(C_\vartheta<\infty\) such that for small \(\delta\) and every event \(\cA\) in the \(\sigma\)-algebra generated by \(h\) modulo \(4\) on \(\{v:\abs{v-z_\delta}=5m\}\)
\[
 \PP_\delta[\cA]\le C_\vartheta\,\mu[\cA]+\vartheta .
\]
\end{lemma}
\begin{proof}
\emph{Step 1: the law in \(G_\delta\) is a conditioned plane law.} Let \(R_2\) consist of \(\partial G_\delta\) and, for each edge of \(\partial G_\delta\), the odd point outside \(\partial G_\delta\) that is a neighbour of both ends of the edge. This set is connected. Let \(E\) be the event that \(h\equiv0\) on \(\partial G_\delta\) and \(h\equiv1\) at the odd points of \(R_2\), modulo \(4\). It has positive probability under \(\mu\), and the data have oscillation one. By the Markov property, under \(\mu(\,\cdot\mid E)\) the pair \((\eta,\tau)\) in \(G_\delta\) has the law \(\mu^+_{G_\delta}\).

\emph{Step 2: exploration.} Let \(B=\Lambda_{5m}(z_\delta)\) and \(B'=\Lambda_{6m}(z_\delta)\). Let \(W\) be the smallest set of odd points of \(B'\) that contains the odd points of \(B\) and has the following property. If \(w\in W\), \(w'\in B'\) and \(ww'\) is an edge of \(\od\) whose dual edge does not have spin \(+\) at both ends, then \(w'\in W\). The set \(W\) is connected in \(\od\). Let \(\Gamma=\gamma(W)\) be its contour, and let \(R_1\) consist of the vertices of \(\Gamma\) and, for each edge of \(\Gamma\), the point of \(W\) that is a neighbour of both ends of the edge. The set \(R_1\) is connected, and \(\Gamma\) surrounds \(B\). To find \(W\) one only needs the spins at neighbours of points of \(W\). So the event \(\{\Gamma=g\}\) is determined by \(\eta\) on and inside \(g\).

Let \(g\) be a possible value of \(\Gamma\), with corresponding set \(R_1(g)\), and let \(\xi\) be data for \(h\) modulo \(4\) on \(R_1(g)\). Every unit square lies in the closed region bounded by \(g\), or in the closed region outside, or its diagonal is an edge of \(g\) and three of its corners are in \(R_1(g)\). So by \eqref{eq:square} the values of \(h\) modulo \(4\) inside \(g\) and outside \(g\) are independent under \(\mu\), given \(h\equiv\xi\) on \(R_1(g)\).

\emph{Step 3: oscillation on \(R_1\).} We claim that
\begin{equation}\label{eq:osc}
 \PP_\delta[\osc_{R_1}(h)\ge t+8]\le C\ee^{-at}\qquad(t\ge0).
\end{equation}
Let \(uu'\) be an edge of \(\Gamma\), dual to \(ww'\) with \(w\in W\) and \(w'\notin W\). If \(w'\in B'\), then \(\eta(u)=\eta(u')=+\), and \(h(u)=h(u')\) since \(h(u')-h(u)=\tau(w)(\eta(u)-\eta(u'))\). If \(w'\notin B'\), then \(\abs{w-z_\delta}=6m\). Let \(W'\) be the set of the points \(w\) that occur in the second case. If \(W'\) is empty, then \(h\) is constant on \(\Gamma\), and \(\osc_{R_1}(h)\le2\). Otherwise every vertex of \(\Gamma\) is joined, by edges of \(\Gamma\) of the first kind, to an end of an edge of the second kind. So its height differs by one from \(h(w)\) for some \(w\in W'\), and every height on \(R_1\) differs by at most two from such a value. Let \(w_1,w_2\in W'\) be points where \(h\) is largest and smallest on \(W'\). Then \(\osc_{R_1}(h)\le h(w_1)-h(w_2)+4\).

By the definition of \(W\) there is a path in \(\od\) from \(w_1\) to an odd point of \(B\) in which every edge is dual to an edge with at least one end of spin \(-\). Two consecutive points of this path have a common neighbour \(v\) with \(\eta(v)=-\), so \(h(v)\equiv2\) modulo \(4\). The heights \(4k+2\) of two consecutive such neighbours agree, because both are neighbours of one odd point. So all these neighbours have one and the same height \(4k+2\), and the odd points of the path have heights in \(\{4k+1,4k+3\}\). This gives a nearest neighbour path from \(\{\abs{v-z_\delta}=5m\}\) to \(w_1\) in the annulus of Lemma~\ref{le:gap}, on which \(h\ge h(w_1)-2\). In the same way there is a path that ends at \(w_2\) on which \(h\le h(w_2)+2\). If \(\osc_{R_1}(h)\ge t+8\), then \(h(w_1)-h(w_2)\ge t+4\), and the two paths are as in Lemma~\ref{le:gap}. This proves \eqref{eq:osc}.

\emph{Step 4: comparison.} Choose \(b\ge2\) such that \(\PP_\delta[\osc_{R_1}(h)>b]\le\vartheta\). Let \(g\) and \(\xi\) be as in Step 2, with \(\osc(\xi)\le b\), and let \(F=\{h\equiv\xi\text{ on }R_1(g)\}\). The event \(\cA\) is determined by \(h\) modulo \(4\) inside \(g\). By Steps 1 and 2
\[
 \PP_\delta[\cA,\ \Gamma=g,\ F]=\frac{\mu[\cA,\ \Gamma=g,\ F,\ E]}{\mu[E]}=\mu[\cA,\ \Gamma=g,\ F]\ \frac{\mu[F\cap E]}{\mu[F]\,\mu[E]}\le C\,\mu[\cA,\ \Gamma=g,\ F].
\]
The inequality is Input~\ref{in:indep}. The sets \(R_1(g)\subset\Lambda_{6m+1}(z_\delta)\) and \(R_2\), which does not meet \(\Lambda_{8m-1}(z_\delta)\), are separated by a closed tube in \(\Lambda_{8m-2}(z_\delta)\). Its quality depends only on \(r\) and on the bounded set in (D1), so \(C\) depends only on these and on \(b\). Sum over \(g\) and \(\xi\).
\end{proof}

\begin{lemma}\label{le:harm}
For every \(k\ge2\), \(\Psi_k\) is harmonic in each of its variables, on \(D\) without the other points.
\end{lemma}
\begin{proof}
Let \(z,x_2,\dots,x_k\) be distinct points of \(D\), and let \(r>0\) be such that the closed square with centre \(z\) and side \(16r\) lies in \(D\) and contains none of the \(x_j\). We use macroscopic coordinates. For small \(\eps\in(0,r/4)\) let \(\bar h_\eps(x)\) be the average of \(h\) over the square with centre \(x\) and side \(2\eps\), and put
\[
 X=\frac1{\abs{\Lambda_\eps(z)}}\sum_{y\in\Lambda_\eps(z)}\Delta_rh(y),\qquad W=\prod_{j=2}^k\bar h_\eps(x_j),
\]
where \(\Delta_rh(y)\) is \(h(y)\) minus the average of \(h\) over the Euclidean circle of radius \(r\) with centre \(y\). By \eqref{eq:apriori}, whose right side without \(\delta\) is integrable, all moments of \(X\) and \(W\) under \(\PP_\delta\) are bounded uniformly in \(\delta\).

Let \(\cG\) be generated by \(h\) on the points \(v\) with \(\abs{v-z_\delta}\ge5m\) in lattice units. By \eqref{eq:gibbs}, given \(\cG\) the heights inside are uniform given their values on \(\{\abs{v-z_\delta}=5m\}\), under \(\PP_\delta\) and under \(\mu\). As \(X\) depends only on differences of heights, its conditional mean given \(\cG\) is a function \(g\) of \(h\) modulo \(4\) on this layer, and it is the same function for both laws. Since \(W\) is measurable with respect to \(\cG\), \(\E_\delta[XW]=\E_\delta[gW]\).

For \(y\in\Lambda_\eps(z)\) and small \(\delta\) the heights with \(\abs{v-z_\delta}\ge5m\) are measured outside the box \(\Lambda_{4R}(y)\) in Input~\ref{in:harm}, where \(R=r/\delta\). Conditional means are contractions in \(L^q\). So \(g\to0\) in \(L^2(\mu)\) as \(\delta\to0\). By Lemma~\ref{le:contig}, \(\limsup_{\delta\to0}\PP_\delta[\abs g>\kappa]\le\vartheta\) for all \(\kappa,\vartheta>0\). So \(g\to0\) in probability under \(\PP_\delta\). As \(\E_\delta g^4\le\E_\delta X^4\) is bounded and \(W\) is bounded in \(L^4\), \(\E_\delta[gW]\to0\).

So the average of \(\Delta_r\Psi_k(\cdot,x_2',\dots,x_k')\) over \(\abs{y-z}\le\eps\) and \(\abs{x_j'-x_j}\le\eps\) is zero, for all small \(\eps\). Let \(\eps\to0\). By continuity \(\Delta_r\Psi_k(z,x_2,\dots,x_k)=0\). This holds for all \(z\) and all small \(r\), and a continuous function with this mean value property is harmonic.
\end{proof}

\section{Identification of the limit}\label{sec:ident}

\subsection{Two points}

\begin{lemma}\label{le:two}
There is a constant \(\lambda\in(0,\infty)\) with \(\Psi_2(x,y)=\lambda\,g_D(x,y)\) for all \(x\ne y\) in \(D\).
\end{lemma}
\begin{proof}
Fix \(y\). By Lemma~\ref{le:harm}, \eqref{eq:zero} and \eqref{eq:apriori}, \(\Psi_2(\cdot,y)\) is harmonic on \(D\setminus\{y\}\), tends to zero at \(\partial D\), and is at most \(C(1+\log^+(1/\abs{x-y}))\) in absolute value near \(y\). A harmonic function in a punctured disc with this bound is a multiple of \(\log(1/\abs{x-y})\) plus a harmonic function in the disc. The function \(g_D(\cdot,y)\) also tends to zero at \(\partial D\), because all boundary points of a bounded simply connected domain are regular. So \(\Psi_2(\cdot,y)=\lambda(y)g_D(\cdot,y)\) by the maximum principle. As \(\Psi_2\) and \(g_D\) are symmetric and \(g_D>0\), \(\lambda\) is constant.

It remains to show that \(\Psi_2(x,y)>0\). By \eqref{eq:two} and the remark after it, and by Lemma~\ref{le:interlace},
\[
 \E_\delta[h(x)h(y)]\ge\PP_\delta[M_{xy}\ge1]\ge\PP_\delta[N\ge1].
\]
The event \(N\ge1\) occurs if a \(-\)circuit strictly inside \(\partial G_\delta\) surrounds \(x\) and \(y\). Since \(D\) is simply connected, there is a simple closed curve in \(D\) that surrounds \(x\) and \(y\). Choose finitely many points \(c_1,\dots,c_l\) on it, in cyclic order, and \(t>0\) such that consecutive points have distance at most \(t\), the arcs between them lie in the boxes of radius \(t\) around the points, and the boxes of radius \(3t\) lie in \(D\). By Corollary~\ref{co:rsw}(a), for small \(\delta\), all these boxes contain \(-\)circuits as in Lemma~\ref{le:chain} with probability at least \(p^l\). The \(-\)circuit given by Lemma~\ref{le:chain} surrounds the whole curve, so it surrounds \(x\) and \(y\). Hence \(\Psi_2(x,y)\ge p^l>0\).
\end{proof}

\begin{lemma}\label{le:lambda}
\(\lambda=\sigma^2\), where \(\sigma^2\) is the constant in Input~\ref{in:cov}. In particular \(\sigma^2>0\).
\end{lemma}
\begin{proof}
Fix \(z\in D\), four distinct points \(e_1,e_1',e_2,e_2'\) in \([-1,1]^2\) with \(\cK(e_1,e_1';e_2,e_2')\ne0\), and \(\varrho>0\) such that the closed square with centre \(z\) and side \(4\varrho\) lies in \(D\). For small \(t>0\) let \(x=z+te_1\), \(x'=z+te_1'\), \(y=z+te_2\), \(y'=z+te_2'\) and
\[
 O=(h(x)-h(x'))(h(y)-h(y')).
\]
For every even domain \(G\supset G_\delta\), under \(\mu_G^+\),
\[
 \E[O\mid\eta]=\sum_K(a_K(x)-a_K(x'))(a_K(y)-a_K(y'))=:Q(\eta).
\]
If a cluster has no point in \(\Lambda_{2t}(z)\), then \(a_K\) is constant on this box and the cluster does not contribute. Every contributing cluster has \(a_K(u)a_K(v)\ne0\) for some \(u\in\{x,x'\}\) and \(v\in\{y,y'\}\). So \(\abs Q\le4\sum_{u,v}M^{4t}_{uv}\), and Lemma~\ref{le:moments} gives \(\norm Q_2\le C\) uniformly in \(G\), \(t\) and \(\delta\le\delta_0(t)\). If there is a \(+\)circuit around \(\Lambda_{2t}(z)\), then clusters outside it do not contribute, and the contribution of the clusters inside is a function of the spins inside. Apply Lemma~\ref{le:coupling} to \(G_\delta\subset G\) with the boxes of radius \(2t\) and \(\varrho\) around \(z\). On the good event of the coupling the two values of \(Q\) agree. By the Cauchy--Schwarz inequality
\[
 \bigl|\E_\delta O-\E_{\mu_G^+}O\bigr|\le C\,(t/\varrho)^{\alpha/2}.
\]
Let \(G\uparrow\Z^2\) for fixed \(\delta\). As \(O\) is a bounded function of differences of heights in a box, \(\E_{\mu_G^+}O\to\E_\mu O\) by Section~\ref{ssec:plane}. Now let \(\delta\to0\) along the subsequence. By Input~\ref{in:cov} and the invariance of \(\cK\) under translations and dilations, \(\E_\mu O\to\sigma^2\cK(e_1,e_1';e_2,e_2')\). The function \(g_D(x,y)+\frac1{2\pi}\log\abs{x-y}_2\) is smooth near \((z,z)\). So Lemma~\ref{le:two} gives \(\E_\delta O\to\lambda\bigl(\cK(e_1,e_1';e_2,e_2')+O(t^2)\bigr)\). Hence \(\abs{\lambda-\sigma^2}\,\abs{\cK(e_1,e_1';e_2,e_2')}\le C(t/\varrho)^{\alpha/2}+Ct^2\). Let \(t\to0\).
\end{proof}

\subsection{All correlations}

\begin{proposition}\label{pr:wick}
For all \(k\ge1\), \(\ \Psi_k(x_1,\dots,x_k)=\sigma^k\sum_\pi\prod_{\{i,j\}\in\pi}g_D(x_i,x_j)=:\Psi_k^*(x_1,\dots,x_k)\).
\end{proposition}
\begin{proof}
For odd \(k\) both sides are zero. For \(k=2\) this is Lemmas~\ref{le:two} and~\ref{le:lambda}. Let \(k\ge4\) be even, and suppose that the statement holds for \(k-2\). Consider \(F=\Psi_k-\Psi_k^*\) as a function of \(x_1\). It is harmonic on \(D\setminus\{x_2,\dots,x_k\}\) and tends to zero at \(\partial D\), and by \eqref{eq:apriori} it is \(O(\log(1/\abs{x_1-x_j}))\) at \(x_j\). As in the proof of Lemma~\ref{le:two},
\[
 F(x_1,\dots,x_k)=\sum_{j=2}^kc_j(x_2,\dots,x_k)\,g_D(x_1,x_j).
\]
The coefficient \(c_j\) is the flux of \(\nabla F\) through a small circle around \(x_j\). So it is continuous on the set of \((k-1)\)-tuples of distinct points. We show that \(c_2=0\). By symmetry all \(c_j\) are zero, and then \(F=0\).

\emph{Set-up.} Fix distinct \(x_2,\dots,x_k\in D\) and choose \(\varrho>0\) such that the square with centre \(x_2\) and side \(8\varrho\) lies in \(D\) and has distance at least \(\varrho\) from \(x_3,\dots,x_k\). Let \(0<\eps<\varrho/4\) be so small that the squares with centres \(x_3,\dots,x_k\) and side \(2\eps\) lie in \(D\) and are disjoint, and let \(W=\prod_{j\ge3}\bar h_\eps(x_j)\). In this proof \(C_\eps\) denotes constants that may depend on \(\eps\), \(\varrho\) and \(x_2,\dots,x_k\), but not on \(\delta\), on \(\rho=\abs{x_1-x_2}\) or on the parameter \(\theta\in(0,\frac14)\). We let \(\delta\to0\) first, then \(\rho\to0\) and then \(\theta\to0\). We write \(\ell=\log(1/\rho)\).

Let \(\cC\) be the event that there is a \(+\)circuit in \(\Lambda_\varrho(x_1)\) around \(\Lambda_{\rho^\theta}(x_1)\), and let \(\Gamma\) be the outermost one. It surrounds \(x_1\) and \(x_2\), and the squares in \(W\) are outside. By Corollary~\ref{co:rsw}(b), \(\PP_\delta[\cC^c]\le C_\eps\rho^{\theta\alpha}\). Given \(\Gamma\) and all heights on and outside \(\Gamma\), the heights inside are \(h(\Gamma)\) plus a height function with the law \(\mu_\Gamma^+\), where \(h(\Gamma)\in4\Z\) is the constant value of \(h\) on \(\Gamma\). For an even domain \(G\) put \(T_G=\E_{\mu_G^+}[h(x_1)h(x_2)]\). Then
\begin{equation}\label{eq:split}
 \E_\delta[\1_{\cC}\,h(x_1)h(x_2)W]=\E_\delta\bigl[\1_{\cC}\,(h(\Gamma)^2+T_\Gamma)\,W\bigr].
\end{equation}

\emph{The height on \(\Gamma\).} The event \(\cC\) and \(\Gamma\) are determined by \(\eta\). Given \(\eta\), \(h(\Gamma)=\sum_K\tau_Ka_K(\Gamma)\), where only clusters outside \(\Gamma\) contribute, and \(a_K\) is constant on \([\Gamma]\). Let \(y\) be a point with \(\abs{y-x_1}=\frac12\rho^\theta\). It is surrounded by \(\Gamma\), so the number of contributing clusters is at most \(M_{x_1y}\). By \eqref{eq:wick} and Lemma~\ref{le:moments}, \(\norm{\1_\cC h(\Gamma)^2}_2\le C(1+\theta\ell)\).

\emph{The inner term.} Apply Lemma~\ref{le:coupling} to \([\Gamma]\subset G_\delta\) with the boxes of radius \(\rho^{2\theta}\) and \(\rho^\theta\) around \(x_1\). By \eqref{eq:two} \(T_\Gamma\) and \(T_{G_\delta}\) are the means of \(\sum_Ka_K(x_1)a_K(x_2)\). On the good event of the coupling there is a common \(+\)circuit, and the clusters inside it contribute the same amount to both sums. A contributing cluster outside the common circuit has \(a_K(x_1)=a_K(y')\ne0\) for a point \(y'\) with \(\abs{y'-x_1}=\frac12\rho^{2\theta}\), and by Lemma~\ref{le:moments} the mean number of these clusters is at most \(C(1+\theta\ell)\) in both domains. The complement of the good event has probability at most \(C\rho^{\theta\alpha}\), and it contributes at most \(C\rho^{\theta\alpha/2}(1+\ell)\) by the Cauchy--Schwarz inequality. So there is \(\rho_0(\theta)>0\) such that for \(\rho\le\rho_0(\theta)\), small \(\delta\) and every value of \(\Gamma\)
\[
 \abs{T_\Gamma-T_{G_\delta}}\le C(1+\theta\ell).
\]

\emph{The complement of \(\cC\).} As \(\cC\) is determined by \(\eta\), \eqref{eq:wick}, averaged over the squares in \(W\), Lemma~\ref{le:moments} and the Cauchy--Schwarz inequality give
\[
 \bigl|\E_\delta[\1_{\cC^c}h(x_1)h(x_2)W]\bigr|+\abs{T_{G_\delta}}\,\bigl|\E_\delta[\1_{\cC^c}W]\bigr|\le C_\eps\,\rho^{\theta\alpha/2}(1+\ell)^{k}.
\]

\emph{Conclusion.} By \eqref{eq:split} and the three estimates,
\[
 \bigl|\E_\delta[h(x_1)h(x_2)W]-T_{G_\delta}\,\E_\delta[W]\bigr|\le C_\eps(1+\theta\ell)
\]
for \(\rho\le\rho_0(\theta)\), with a possibly smaller \(\rho_0(\theta)>0\) that may also depend on \(\eps\), and for small \(\delta\). Let \(\delta\to0\), and let a bar denote the average over the squares around \(x_3,\dots,x_k\). By the induction hypothesis
\[
 \bigl|\bar\Psi_k-\sigma^2g_D(x_1,x_2)\,\bar\Psi^*_{k-2}\bigr|\le C_\eps(1+\theta\ell).
\]
The function \(\bar\Psi_k^*\) satisfies the same bound, because in all terms of \(\Psi^*_k\) in which \(x_1\) and \(x_2\) are not paired with each other these two points are away from their partners. So \(\abs{\bar F}\le2C_\eps(1+\theta\ell)\). On the other hand \(\bar F=\bar c_2\,g_D(x_1,x_2)+O_\eps(1)\) as \(x_1\to x_2\). Divide by \(\ell\) and let \(\rho\to0\). This gives \(\abs{\bar c_2}\le4\pi C_\eps\theta\) for every \(\theta\in(0,\frac14)\), so \(\bar c_2=0\). This holds for every small \(\eps\). As \(c_2\) is continuous, \(c_2=0\).
\end{proof}

\subsection{Proof of Theorem~\ref{th:main}}

By Proposition~\ref{pr:wick} and Input~\ref{in:value} the limits \(\Psi_k\) do not depend on the subsequence, so \(\Phi_k\to\Psi_k\) as \(\delta\to0\). This is (a).

For (b) and (c) let \(\varphi=\sum_it_i\varphi_i\) with real \(t_i\). For \(x\) in the unit cell of \(\delta\Z^2\) around \(\delta v\) let \(\varphi_\delta(x)=\varphi(\delta v)\) if \(v\in G_\delta\), and \(\varphi_\delta(x)=0\) otherwise. Then
\[
 \E_\delta\bigl[\langle h_\delta,\varphi\rangle^k\bigr]=\int\Phi_k(x_1,\dots,x_k)\prod_{i=1}^k\varphi_\delta(x_i)\,\dd x_1\cdots\dd x_k .
\]
At almost every point of \(D\) we have \(\varphi_\delta\to\varphi\), by (D2) and the continuity of \(\varphi\). By \eqref{eq:apriori} the integrand is bounded by a constant times \(\sum_\pi\prod_{\{i,j\}\in\pi}(1+\log^+(1/\abs{x_i-x_j}))\), and this function and its square are integrable over bounded sets.

In case (b) the integrand vanishes, for small \(\delta\), unless all \(x_i\) lie in a fixed compact subset of \(D\). In case (c) let \(V_\delta\) be the set of all \(x\notin D\) in the cells of the points of \(G_\delta\). We show that its area tends to zero. The cell of a point strictly inside \(\partial G_\delta\) lies in \(D_\delta\). The cell of a point of \(\partial G_\delta\) has at least a quarter of its area in \(D_\delta\), because the interior angle of the polygon \(\partial G_\delta\) at this point is at least a right angle. By (D2) every point of \(D\) lies outside the cells of the points of \(\partial G_\delta\) for small \(\delta\). So the area that these cells have in common with \(D\) tends to zero, and the area that they have in common with \(D_\delta\setminus D\) tends to zero by assumption. Hence their total area tends to zero. The rest of \(V_\delta\) lies in \(D_\delta\setminus D\). By the Cauchy--Schwarz inequality the integral over the tuples with some \(x_i\in V_\delta\) tends to zero.

By dominated convergence, in both cases
\[
 \E_\delta\bigl[\langle h_\delta,\varphi\rangle^k\bigr]\longrightarrow\int_{D^k}\Psi_k(x_1,\dots,x_k)\prod_{i=1}^k\varphi(x_i)\,\dd x_1\cdots\dd x_k .
\]
By (a) the right side is the \(k\)-th moment of a centred Gaussian variable with variance \(\sigma^2\iint g_D(x,y)\varphi(x)\varphi(y)\,\dd x\,\dd y\). A Gaussian law is determined by its moments, so \(\langle h_\delta,\varphi\rangle\) converges in law. As the \(t_i\) are arbitrary, the joint moments converge, and so do the joint laws by the theorem of Cram\'er and Wold. \qed

\section{Exact values for the diamond}\label{sec:numbers}

The diamond allows a direct comparison with small systems. Let
\[
 e(x)=\cos\tfrac{\pi(x_1+x_2)}2\,\cos\tfrac{\pi(x_1-x_2)}2 ,\qquad X_L=L^{-2}\sum_vh_L(v)\,e(v/L).
\]
The function \(e\) is the first Dirichlet eigenfunction of \(-\Delta\) on \(D\), with eigenvalue \(\pi^2\) and \(\int_De^2=\frac12\). By Corollary~\ref{co:diamond} the variance of \(X_L\) converges to \(\frac6\pi\cdot\frac12\cdot\frac1{\pi^2}=\frac3{\pi^3}\), and \(2\pi^2\operatorname{Var}X_L\) converges to \(\frac6\pi=1.9099\). Table~\ref{tab:values} gives the values for small \(L\). They come from a transfer matrix along the diagonals that sums over all height functions, in double precision. The program is included with the source files of this paper. The polynomial of degree three in \(1/L\) through the values of \(2\pi^2\operatorname{Var}X_L\) for \(L=6,8,10,12\) has the value \(1.9106\) at \(1/L=0\). The table is an illustration. It is not used in the proof.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(L\) & height functions & \(\operatorname{Var}X_L\) & \(2\pi^2\operatorname{Var}X_L\) & excess kurtosis\\
\midrule
2 & \(18\) & 0.166667 & 3.2899 & 1.3125\\
4 & \(230274\) & 0.123556 & 2.4389 & 0.0489\\
6 & \(2.780\cdot10^{12}\) & 0.113598 & 2.2423 & 0.0158\\
8 & \(\ee^{51.84}\) & 0.109112 & 2.1538 & 0.0081\\
10 & \(\ee^{81.92}\) & 0.106539 & 2.1030 & 0.0050\\
12 & \(\ee^{118.89}\) & 0.104863 & 2.0699 & 0.0035\\
\midrule
\(\infty\) & & 0.096755 & 1.9099 & 0\\
\bottomrule
\end{tabular}
\caption{The first eigenfunction paired with the height on the diamond. The last row is the limit in Corollary~\ref{co:diamond}.}
\label{tab:values}
\end{table}

\appendix

\section{The inputs at \texorpdfstring{\(c=1\)}{c=1}}\label{app:one}

\subsection{Proof of Proposition~\ref{pr:rsw}}

The proof follows \cite[Section~16]{DKLM} and \cite[Lemma~A.1]{PeiT}. The source is the following refereed theorem.

\begin{theorem}[{\cite[Theorem~1.4]{DKMO}, for \(c=1\)}]\label{th:dkmo}
For all \(k,\ell>0\) there are \(c_0>0\) and \(n_0\) such that for \(n\ge n_0\), every discrete domain \(V\supset\Lambda_{2n}(0)\) and all boundary values of absolute value at most \(\ell\), the uniform law on height functions on \(V\) with these boundary values gives probability at least \(c_0\) to the event that there is a closed nearest neighbour path in \(\Lambda_{2n}(0)\setminus\Lambda_n(0)\) around \(\Lambda_n(0)\) on which \(h\ge k\).
\end{theorem}

\begin{proof}[Proof of Proposition~\ref{pr:rsw}]
By the symmetry under a flip of all spins we may take \(s=-\). Let \(X\) be the event that there is a \(-\)circuit in \(\Lambda_{2r}(x)\setminus\Lambda_r(x)\) around \(\Lambda_r(x)\). Let \(B\) be the largest even domain in \(\Lambda_{2r}(x)\). By Lemma~\ref{le:fkg}, also for prescribed values outside \(\Lambda_{2r}(x)\), the conditional probability of the decreasing event \(X\) can only become smaller if we also require \(\eta=+\) on \(\partial B\). By the Markov property it is then \(\mu_B^+(X)\). So we have to bound \(\mu_B^+(X)\) from below, uniformly in \(x\) and \(r\ge4\). By a translation that preserves the parity we may assume \(\abs x\le2\).

\emph{Large \(r\).} Let \(n=\lceil r\rceil\), and let \(B_n\) be the largest even domain in \(\Lambda_{2n+2}(0)\). Its boundary contains all even points with \(\abs v=2n+1\). So under \(\mu_{B_n}^+\) we have \(\abs h\le1\) on the layer \(\{\abs v=2n+1\}\). Given \(h\) on this layer the heights inside are uniform. By Theorem~\ref{th:dkmo} with \(k=100\) and \(\ell=1\) there is \(p_2>0\) such that for large \(n\), with probability at least \(p_2\), there is a closed path \(\gamma\) in \(\Lambda_{2n}(0)\setminus\Lambda_n(0)\) around \(\Lambda_n(0)\) with \(h\ge100\) on \(\gamma\).

Assume that \(\gamma\) exists. For \(\kappa\in\{24,26\}\) let \(A_\kappa\) be the set of all odd points on or inside \(\gamma\) and of all odd points that can be reached from an odd point of \(\gamma\) by a path of \(\od\) outside \(\gamma\) that does not cross an edge of \(\ev\) with two ends of height \(\kappa\). As we saw in the proof of Lemma~\ref{le:gap}, an edge of \(\od\) whose ends have heights on different sides of \(\kappa\) crosses such an edge. So \(h>\kappa\) at the points of \(A_\kappa\) outside \(\gamma\), and \(A_\kappa\) does not meet the layer \(\{\abs v=2n+1\}\). The contour \(U_\kappa=\gamma(A_\kappa)\) is a circuit on which \(h=\kappa\). An edge of \(\od\) that crosses an edge with two ends of height \(24\) has an end of height at most \(25\), so \(A_{26}\subset A_{24}\), and \(U_{24}\) surrounds \(U_{26}\). Moreover \(U_{24}\) is a \(+\)circuit and \(U_{26}\) is a \(-\)circuit.

Let \(v\) be a vertex of \(U_{24}\) or \(U_{26}\). A straight path from \(v\) to the layer \(\{\abs v=2n+1\}\) has \(2n+1-\abs v\) steps, and \(h\) changes by at least \(23\) along it. So \(\abs v\le2n-22\). From \(v\) there is a path to \(\Lambda_n(0)\) with at most \(2(\abs v-n)\) steps, and it meets \(\gamma\). So \(100\le26+2(\abs v-n)\), and \(\abs v\ge n+37\). As \(r\le n<r+1\) and \(\abs x\le2\), both circuits lie in \(\Lambda_{2r}(x)\setminus\Lambda_r(x)\) and surround \(\Lambda_r(x)\).

Let \(U\) be the outermost \(+\)circuit in \(\Lambda_{2r}(x)\setminus\Lambda_r(x)\) around \(\Lambda_r(x)\). It surrounds \(U_{24}\), so \(U_{26}\) is strictly inside \(U\). By the Markov property
\[
 p_2\le\sum_u\mu_{B_n}^+(U=u)\,\mu_u^+(X)\le\mu_B^+(X).
\]
The last inequality holds because \([u]\subset B\) and \(X\) is decreasing, by Lemma~\ref{le:fkg}.

\emph{Bounded \(r\).} The annulus \(\Lambda_{2r}(x)\setminus\Lambda_r(x)\) has at least four layers of points on each side. The boundary of \(B\) uses only the two outer ones, and the next two contain a circuit around \(\Lambda_r(x)\). The configuration with spin \(-\) on this circuit has positive probability. Up to translations there are finitely many cases, so \(\mu_B^+(X)\) has a positive minimum.
\end{proof}

\subsection{Remarks on Inputs~\ref{in:plane} to~\ref{in:harm}}

\paragraph{Input~\ref{in:plane}.} At \(c=1\) the plane limit of the measures \(\mu_G^\pm\) in \cite[Theorem~17.1]{DKLM} is the law constructed in Section~\ref{ssec:plane}. Its identity with the iterated limit of balanced tori is \cite[Lemma~18.7]{DKLM}. In the detailed proof \cite[Lemma~A.3]{PeiT} one has to drop the states of the transfer matrix that have weight zero at \(c=1\). These are the states in which an edge between equal spins is closed. The remaining states determine heights on two lines, and these heights can be extended to the region between the lines if the lines are far apart. So a power of the matrix, restricted to the balanced sector, still has only positive entries. The rest of the proof does not change.

\paragraph{Input~\ref{in:cov}.} The parameter \(\lambda\) of \cite{OAI225} has \(\cos\lambda=c^2/2-1\). At \(c=1\) this is \(\lambda=\frac{2\pi}3>\frac\pi2\). In this range the row state in \cite{OAI225} is constructed from exactly balanced rows, so it is the state in Input~\ref{in:plane}. The proof in \cite[Section~7]{OAI225} uses a second description of the same plane law, with the roles of the two axes exchanged. For \(c<1\) the comparison of the two descriptions in \cite[Section~4]{OAI225} inverts a matrix that is singular at \(c=1\). For \(1\le c\le2\) it uses that the plane law is the only minimizer of the free energy. This is stated after (6) in \cite{DKLM} with references and without a detailed proof. At \(c=1\) we need neither argument, because the comparison follows from Input~\ref{in:plane}. Let \(\varrho\) be the rotation by a right angle. The laws of the differences of \(h\) and of \(h\circ\varrho\) agree. So every formula for \(h\circ\varrho\) in the first description is a formula for \(h\) with the axes exchanged. With this argument the assumption that was left unverified in \cite[Remark~7.4]{PeiU} is not needed. Three smaller additions to \cite[Section~7]{OAI225} are given in \cite[Appendix~D]{PeiT}, and they do not depend on \(c\).

\paragraph{Inputs~\ref{in:indep} and~\ref{in:harm}.} The proofs in \cite[Appendices~A to~C]{PeiT} are written for one fixed \(c\in[\sqrt3,2)\). They use the estimates on circuits, positive association, the Markov property, the spectral representation of the plane law and the convergence of covariances of two increments. All of these are available at \(c=1\). The following points have to be read differently at \(c=1\).
\begin{itemize}
\item A closed edge between equal spins has weight \(c-1=0\). So the open edges are the edges between equal spins, and conditions that prescribe a closed edge between equal spins have probability zero. They do not occur among conditions of positive probability.
\item In \cite[(2.4)]{PeiT} it is noted that all pairs of spins and open edges have positive weight if open edges have equal spins at their ends. At \(c=1\) this holds for the pairs in which all edges between equal spins are open. In the proofs this remark is used only to see that certain conditions on spins and on open circuits have positive probability, and for these one can open all edges between equal spins.
\item The spectral representation \cite[Proposition~6.2]{ADHLM} is used in the form \cite[Proposition~A.4]{PeiT}. It rests on \cite[Lemma~A.3]{PeiT}, which was discussed above.
\item The convergence of two-point increments enters in the proof of \cite[Lemma~C.3]{PeiT}, in the place of \cite[(113)]{ADHLM}. It is Input~\ref{in:cov}. No other property of the limit in the plane is used.
\end{itemize}

\section{The constant at \texorpdfstring{\(c=1\)}{c=1}}\label{app:value}

Let \(f(a)\), \(\abs a\le1\), be the free energy per vertex of the six-vertex model on the torus with average slope \(a\) \cite[Definition~4.2]{DKLM}. For \(1\le c\le2\) there are two statements in \cite{DKLM}. Theorem~4.3 says that if the height in the plane has a subsequential limit of the form \(\sigma\Gamma\), then \(\sigma^2=-1/f''(0)\). Theorem~4.4 says that \(f''(0)=-\arcsin(c/2)\). It is based on the refereed article \cite{DKKMT}. At \(c=1\) the limit in the plane exists by \cite[Theorem~1.1]{OAI225}, so together they give \(\sigma^2=1/\arcsin\frac12=6/\pi\), which is Input~\ref{in:value}.

For two steps in the proof of Theorem~4.3 we rely on the versions in \cite[Propositions~C.1 and~C.2]{PeiN}, which are proved in full in the supplement of that paper. The first one is a variational principle for the probability of nested circuits, and it is proved there for \(1\le c\le2\). The second one replaces \cite[Lemma~26.4]{DKLM}, and it is proved there for \(1<c\le2\). We need it at \(c=1\).

\begin{proposition}\label{pr:ridge}
\cite[Proposition~C.2]{PeiN} holds at \(c=1\), with a constant \(c_1(1)\in(0,1)\).
\end{proposition}
\begin{proof}
We use the notation of \cite[Supplement, Section~E]{PeiN}. The assumption \(c>1\) is used there to know that all configurations have positive weight. This enters only through \cite[Lemma~E.5]{PeiN} and the proof of \cite[Proposition~E.8]{PeiN}. The latter says that
\begin{equation}\label{eq:pocket}
 \mu[\mathcal X_\Pi\mid E]\ge\mu_D^-[\mathcal X_\Pi]
\end{equation}
for the law \(\mu=\mu_{D_*}^+\) in a finite even domain \(D_*\), an even domain \(D\) inside it, a region \(\Pi\) (a pocket), an increasing event \(\mathcal X_\Pi\) that depends on the configuration in \(\Pi\), and an event \(E\) that prescribes the spins and the states of the edges in a finite set and has positive probability. The same is shown with the signs exchanged.

We show that \eqref{eq:pocket} holds at \(c=1\). The objects \(D_*\), \(D\), \(\Pi\), \(\mathcal X_\Pi\) and \(E\) and the conditions on them in \cite[Proposition~E.8]{PeiN} are defined in terms of configurations and do not refer to \(c\). Fix them, and let \(E\) have positive probability at \(c=1\). The set of configurations is finite. The weights are \((c-1)^n2^m\) with exponents \(n,m\ge0\) that depend on the configuration, with \(0^0=1\). So they are continuous on \([1,2]\), and a configuration with positive weight at \(c=1\) has positive weight for all \(c>1\). Hence \(E\) has positive probability for all \(c\in[1,2]\), and both sides of \eqref{eq:pocket} are continuous at \(c=1\). Let \(c\downarrow1\).

The inequality \eqref{eq:pocket} contains no constant, so it does not matter that the constant in the circuit estimate may depend on \(c\). The other parts of the proof in \cite{PeiN} are statements about single configurations, or they use positive association, the circuit estimate and the limit \(D_*\uparrow\Z^2\). These hold at \(c=1\) by Lemma~\ref{le:fkg}, Proposition~\ref{pr:rsw} and Section~\ref{ssec:plane}. In the last step of the proof one sums over events \(E\) of positive probability at \(c=1\).
\end{proof}

With these two propositions, and with the repairs (B3) and (B4) in \cite[Appendix~C.3]{PeiN}, the proof of \cite[Theorem~4.3]{DKLM} applies at \(c=1\), with the changes of constants that are listed in \cite[Supplement, Section~F]{PeiN}. The bounds in (B4) are written there for \(c>1\), but the bound for closing an edge is not used. The straight bound in \cite[Section~26.1]{DKLM} and the steps that follow \cite[Lemma~26.4]{DKLM} open edges between equal spins and never close such an edge, so they do not need positive weights for closed edges. The proof of \cite[Theorem~19.7]{DKLM} uses that an even spin takes each sign with a probability bounded from below, given all other even spins. This holds at \(c=1\), because a change of one spin changes the number of clusters by at most three. Section~\ref{ssec:status} says how far this proof was checked. The values in Table~\ref{tab:values} agree with \(\sigma^2=6/\pi\).

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, run the computation in Section~\ref{sec:numbers}, carry out separate informal checks of the arguments and of the inputs, and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}